\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\usepackage{tikz}
\usetikzlibrary{patterns,arrows.meta,positioning,calc}
\definecolor{hvt}{HTML}{EC8000}\definecolor{hvtline}{HTML}{C96A00}\definecolor{hvtdark}{HTML}{8F4D00}\definecolor{hvtpale}{HTML}{FBE3C7}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{longtable}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb{E}}
\renewcommand{\Pr}{\mathbb{P}}
\newcommand{\Nn}{\mathcal{N}}
\newcommand{\D}{\mathcal{D}}
\newcommand{\Bin}{\mathrm{Bin}}
\newcommand{\Var}{\mathrm{Var}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Hd}{H}

\title{Fixed-size planted clique detection: the optimal advantage for classical and quantum tests}
\author{Omar Shehab\\[2pt]
{\small Hudson Valley Theorists}\\
{\small\texttt{shehab@hvts.ai}}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
\hyphenpenalty=10000 \exhyphenpenalty=10000 \sloppy
This paper is about detecting a clique planted on exactly $k$ of the $n$ vertices of a
random graph, with $k$ between $n^{1/3}$ and a fixed power of $n$ below $n^{1/2}$. For tests
that receive the graph, classical or quantum, we show that search hardness for the class of
algorithms considered implies that every polynomial-time test in that class has advantage at
most $k^2/n$ up to a factor $n^{o(1)}$; counting edges attains $k^2/n$, so the bound is of the
optimal order. The proof combines a recent prefix argument with a maximal inequality for
martingales, the embedding and peeling lemmas of an earlier paper, and the reductions of
Hirahara and Shimizu, and uses the test only as a black box, which is why it holds for
quantum tests under the quantum search conjecture. Further consequences for quantum
algorithms are recorded: the forms of the conjecture read here are equivalent for quantum
algorithms, the bound extends to planted subgraphs of every density, the quantum hardness of
Betti number estimation follows from search hardness alone, and $T$ quantum queries give
advantage at most $4Tk/n$. Phase diagrams collect the known results and the new ones.
\end{abstract}

\section{Introduction}

\subsection{The problem}

A clique is \emph{planted} in a random graph when a set of vertices is chosen and every pair
inside it is made an edge, the other pairs being left to chance. The question is whether the
result can be told apart from a random graph without a planted set, and, if so, by what
means and at what cost. Throughout, the random graph is $G(n,1/2)$, in which each of the
$M=\binom n2$ pairs is an edge independently with probability $1/2$, and the planted set has
exactly $k$ vertices, chosen uniformly; we write $\Nn$ for the first law and $\D_k$ for the
second, and $m=\binom k2$ for the number of planted pairs.

Two tasks are distinguished. \emph{Search} asks for the planted set. \emph{Detection} asks for
one bit: planted or not. A detection procedure is a \emph{test}, and its \emph{advantage} is the
difference between its probabilities of answering ``planted'' under the two laws. Detection
with error tending to zero needs advantage tending to one; the weaker question, whether
\emph{any} non-vanishing advantage is possible, is the one that has turned out to be
delicate, and it is the question of this paper. A test may be limited in computation
(polynomial time) or not (the information-theoretic question); the two questions have
different answers, and the gap between them is the subject.

The information-theoretic answer is classical. The largest clique of $G(n,1/2)$ has about
$2\log_2n$ vertices, so below that size the planted graph is statistically close to a random
one and no test has non-vanishing advantage, while above it a search over all $k$-subsets
finds the planted clique in time $n^{O(\log n)}$. The computational answer is a conjecture.
Degree counting finds the planted vertices once $k$ is of order $\sqrt{n\log n}$ \cite{Kuc95} and a
spectral method once $k$ is of order $\sqrt n$ \cite{AKS98}; no polynomial-time algorithm is known for any
smaller size, and the \emph{planted clique conjecture} says that none exists. Several
restricted classes of algorithms are known to fail below $\sqrt n$ \cite{Jer92,FGRVX17,BHKKMP19}, which is the evidence for
the conjecture. The conjecture has been stated in many forms, differing in how the size of the
clique is chosen, in whether detection or search is asked for, and in how much advantage is
allowed; most of these forms are now known to be equivalent, but the form in which the
clique has exactly $k$ vertices and the question is non-vanishing advantage at a fixed
exponent $k=n^{\alpha}$, $\tfrac13\le\alpha<\tfrac12$, resisted, and that is where the first
result of this paper enters.

Quantum computation enters in two ways. A quantum algorithm may be given the graph as
classical data, in which case the question is whether quantum polynomial time can do what
classical polynomial time conjecturally cannot. Or the graph may be given as a quantum
state: as one coherent superposition over all graphs weighted by the square roots of their
probabilities, or as some number of copies of a state on $\log_2M$ qubits whose amplitude
signs are the edge indicators (a \emph{phase state}). In the second encoding the question
becomes how many copies are needed, and it is information-theoretic again. The quantum forms
of the question entered the planted clique literature in 2026: the quantum conjecture for a
classical graph in \cite{SSW26}, and the two quantum encodings in \cite{HDK26}.

Copies of a phase state, and the recovery of the planted set from them, are the subject of two companion papers in preparation~\cite{PII,PIII}; this paper is about inputs that are a graph.

\subsection{What this paper adds}

\emph{One classical graph} (Section~\ref{sec:classical}). Theorem~\ref{thm:main}: if finding a
planted clique is hard for polynomial-time algorithms, classical or quantum as the case may
be, then every polynomial-time test of the same kind has advantage at most $(k^2/n)\,n^{\gamma}$
at every fixed size $k\le n^{1/2-\gamma}$, for every $\gamma>0$. Edge counting attains order
$k^2/n$. For classical tests the earlier bounds are shown in Figure~\ref{fig:rates}; for quantum
tests vanishing advantage had been assumed \cite{SSW26,HDK26}.

\emph{One coherent sample of the graph distribution.} Detection is easy \cite{HDK26}; nothing is
added here.

\emph{Further consequences} (Section~\ref{sec:more}). For quantum algorithms the forms of the
conjecture in \cite[Theorem 1.3]{HS24} that were read for this purpose are equivalent
(Proposition~\ref{prop:class}); Theorem~\ref{thm:main} extends to planted subgraphs of every
density (Corollary~\ref{cor:dense}); the quantum hardness of Betti number estimation of
\cite{SSW26} follows from search hardness alone (Corollary~\ref{cor:betti}); and $T$ quantum
queries give advantage at most $4Tk/n$ (Proposition~\ref{prop:query}). Section~\ref{sec:pass}
records, family by family, the second pass through the techniques of \cite{H} that led to
these, and Section~\ref{sec:hull} places the results in the technique hull of~\cite{H} and records what changed from the earlier version of that hull.

\emph{Earlier papers by the author.} The five papers \cite{A,B,D,F,H} cited below were posted on anonymath.ai without author names. All five were submitted there by the author of the present paper, and, like this paper, they were written with an AI system. Row (b) of Figure~\ref{fig:diagram}, with the exponents $2/5$ and $3/7$, records those earlier results.

Numbered statements of the companion papers are cited with a roman prefix, numbered as in the versions in preparation: a number such as II.2.3 is statement~2.3 of~\cite{PII}, and III refers likewise to~\cite{PIII}.

\subsection{The phase diagram}

Figures~\ref{fig:diagram} and~\ref{fig:quantum} collect what is known, one figure for each kind
of test, in the form of a phase diagram; the rows (a) to (g) are numbered across the two
figures and are ordered in time, so that the diagrams can be read as a history: each row
records what was known after one paper or one argument, and the shaded cells are the ones that
moved. Both figures have the clique size $k$ on a logarithmic horizontal axis, from the
statistical threshold $2\log_2n$ to $\sqrt n$ and beyond, and one row for each state of
knowledge: ``no'' in a cell means that every polynomial-time test of the class in question has
vanishing advantage at those sizes, under the search form of the conjecture; ``open'' means
that no such statement was known; ``easy'' means that a polynomial-time test with constant
advantage exists. Figure~\ref{fig:rates} plots the exponent of the best known bound on the
advantage against the exponent of $k$, so that the successive improvements can be compared by
their slopes. The captions state which rows are conditional and which cell records an
assumption rather than a result. The corresponding diagram for copies of a phase state is
in~\cite{PII}, in preparation.

\begin{figure}[t]
\centering
\scalebox{0.92}{\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\def\cells#1{\draw (0,#1) rectangle (1.8,#1+0.6); \node at (0.9,#1+0.3) {\footnotesize impossible};
  \draw (10.6,#1) rectangle (13,#1+0.6); \node at (11.8,#1+0.3) {easy};}
\def\kaxis#1{\foreach \x/\l in {1.8/{2\log_2 n}, 4.6/{n^{1/3}}, 6.4/{n^{2/5}}, 9.0/{n^{3/7}}, 10.6/{n^{1/2}}}
  \draw (\x,#1)--(\x,#1-0.15) node[below] {$\l$};}
\node[anchor=west] at (-0.1,12.95) {\textbf{Detection with error $o(1)$, the standard picture} (unchanged throughout)};
\cells{12.0}
\draw (1.8,12.0) rectangle (10.6,12.6); \node at (6.2,12.3) {hard (conjectured)};
\node[anchor=west] at (-0.1,11.35) {\textbf{Classical tests, clique on exactly $k$ vertices:} is non-vanishing advantage possible?};
\node[anchor=west] at (-0.1,10.8) {(a) As of \cite{HS24}};
\cells{9.9}
\draw (1.8,9.9) rectangle (4.6,10.5); \node at (3.2,10.2) {no \cite{HS24}};
\draw[dashed] (4.6,9.9) rectangle (10.6,10.5); \node at (7.6,10.2) {open};
\node[anchor=west] at (-0.1,9.4) {(b) With \cite{B,D}};
\cells{8.5}
\draw (1.8,8.5) rectangle (4.6,9.1); \node at (3.2,8.8) {no \cite{HS24}};
\draw[fill=black!10] (4.6,8.5) rectangle (6.4,9.1); \node at (5.5,8.8) {no \cite{B}};
\draw[fill=black!10] (6.4,8.5) rectangle (9.0,9.1); \node at (7.7,8.8) {no \cite{D}};
\draw[dashed] (9.0,8.5) rectangle (10.6,9.1); \node at (9.8,8.8) {open};
\node[anchor=west] at (-0.1,8.0) {(c) With the prefix argument \cite{PA}};
\cells{7.1}
\draw[fill=black!10] (1.8,7.1) rectangle (10.6,7.7); \node at (6.2,7.4) {no, for every $k\le n^{1/2-\varepsilon}$};
\node[anchor=west] at (-0.1,6.6) {(d) This paper (Theorem~\ref{thm:main})};
\cells{5.7}
\draw[fill=black!22] (1.8,5.7) rectangle (10.6,6.3); \node at (6.2,6.0) {no; advantage at most $(k^2/n)\,n^{o(1)}$, the optimal order};
\kaxis{5.7}
\end{tikzpicture}}
\caption{\small Classical tests. The clique size $k$ runs from left to right on a logarithmic
scale. Rows (a) to (d) assume the classical planted clique conjecture in its search form;
``no'' means that every polynomial-time test has vanishing advantage, ``easy'' that a
polynomial-time test with constant advantage exists. Solid cells are theorems; dashed cells are
open. Boundaries are up to factors $n^{o(1)}$. Shading marks the steps after \cite{HS24}; the
darker cell is Theorem~\ref{thm:main}.}\label{fig:diagram}
\end{figure}

\begin{figure}[t]
\centering
\scalebox{0.92}{\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\def\cells#1{\draw (0,#1) rectangle (1.8,#1+0.6); \node at (0.9,#1+0.3) {\footnotesize impossible};
  \draw (10.6,#1) rectangle (13,#1+0.6); \node at (11.8,#1+0.3) {easy};}
\def\kaxis#1{\foreach \x/\l in {1.8/{2\log_2 n}, 4.6/{n^{1/3}}, 6.4/{n^{2/5}}, 9.0/{n^{3/7}}, 10.6/{n^{1/2}}}
  \draw (\x,#1)--(\x,#1-0.15) node[below] {$\l$};}
\node[anchor=west] at (-0.1,5.05) {\textbf{Quantum tests, clique on exactly $k$ vertices:} is non-vanishing advantage possible?};
\node[anchor=west] at (-0.1,4.5) {(e) One classical graph, before this paper};
\cells{3.6}
\draw[dashed] (1.8,3.6) rectangle (10.6,4.2); \node at (6.2,3.9) {no, assumed as a separate conjecture \cite{HDK26,SSW26}};
\node[anchor=west] at (-0.1,3.1) {(f) One classical graph, this paper (Theorem~\ref{thm:main})};
\cells{2.2}
\draw[fill=black!22] (1.8,2.2) rectangle (10.6,2.8); \node at (6.2,2.5) {\footnotesize no; at most $(k^2/n)\,n^{o(1)}$ under quantum search hardness};
\node[anchor=west] at (-0.1,1.7) {(g) One coherent sample of the graph distribution \cite{HDK26}};
\draw (0,0.8) rectangle (1.8,1.4); \node at (0.9,1.1) {\footnotesize impossible};
\draw (1.8,0.8) rectangle (13,1.4); \node at (7.4,1.1) {easy, in quadratic time};
\kaxis{0.8}
\end{tikzpicture}}
\caption{\small Quantum tests on the inputs of Figure~\ref{fig:diagram}: a classical graph, or
one coherent sample of the graph distribution. Same axis and conventions as Figure~\ref{fig:diagram}.
Row (e) records an assumption, not a result. Row (f) assumes quantum search hardness and is
Theorem~\ref{thm:main}; its boundaries are those of rows (c) and (d). Row (g) is an algorithm of
\cite{HDK26} and needs no assumption.}\label{fig:quantum}
\end{figure}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=20cm,y=4.2cm,font=\small]
\draw[->] (0,0)--(0.53,0) node[right] {$\alpha$};
\draw[->] (0,-1.05)--(0,0.12) node[above] {exponent};
\foreach \x/\l in {0.3333/{\tfrac13},0.4286/{\tfrac37},0.5/{\tfrac12}} \draw (\x,0.02)--(\x,-0.02) node[below] {$\l$};
\foreach \y in {-1,-0.5} \draw (0.004,\y)--(-0.004,\y) node[left] {$\y$};
\node[left] at (-0.004,0) {$0$};
\draw[dashed] (0,-0.5)--(0.3333,0) node[pos=0.42,above,sloped] {\footnotesize \cite{HS24}};
\draw[dashdotted] (0,-0.5)--(0.4286,0) node[pos=0.72,below,sloped] {\footnotesize \cite{D}};
\draw[densely dotted,thick] (0,-0.0625)--(0.5,0) node[pos=0.18,above] {\footnotesize \cite{PA}};
\draw[very thick] (0,-1)--(0.5,0) node[pos=0.45,below,sloped] {\footnotesize this paper $=$ edge counting};
\end{tikzpicture}
\caption{Bounds on the advantage of polynomial-time tests against a clique of exactly
$k=n^{\alpha}$ vertices, assuming the search conjecture: the advantage is at most $n^{e+o(1)}$,
and $e$ is plotted. Dashed: $(3\alpha-1)/2$ \cite{HS24}. Dash-dotted: $7\alpha/6-1/2$ \cite{D}.
Dotted: $-(1/2-\alpha)/8$, the rate stated in \cite{PA}. Thick: $2\alpha-1$, Theorem~\ref{thm:main};
edge counting attains this exponent \cite{HS24}, so no bound can lie below the thick line. The
same bounds hold for quantum tests under quantum search hardness, by the same proofs.}\label{fig:rates}
\end{figure}

\clearpage
\subsection{History of the diagram}\label{sec:history}

This subsection recounts the origin of each row of Figures~\ref{fig:diagram} and~\ref{fig:quantum}, row by row. It
is a guide to the sources, not a survey; the statements about the literature before 2024
follow the accounts in \cite{HS24,HDK26,SSW26}.

\paragraph{The top row.} The problem of finding a clique planted in a random graph goes back
to Jerrum \cite{Jer92} and Ku\v{c}era \cite{Kuc95}. The largest clique of $G(n,1/2)$ has about
$2\log_2n$ vertices \cite{BE76}, so below that size a planted clique cannot be detected at
all, and above it an exhaustive search detects it in quasi-polynomial time. Ku\v{c}era
observed that the planted vertices have the largest degrees once $k$ is of order
$\sqrt{n\log n}$, and Alon, Krivelevich and Sudakov gave a spectral algorithm for $k$ of
order $\sqrt n$ \cite{AKS98}. No polynomial-time algorithm is known below $\sqrt n$. Lower
bounds in restricted models support the belief that none exists: the Metropolis process
\cite{Jer92}, statistical queries \cite{FGRVX17}, and the sum-of-squares hierarchy
\cite{BHKKMP19}. The statement that the middle cell is hard is the planted clique
conjecture; it is a conjecture in every row of the figure.

\paragraph{Rows (a) to (d): a clique of exactly $k$ vertices.} The conjecture has been
stated for three ways of choosing the size of the clique: adversarially among sizes above a
bound \cite{AAKMRX07}, binomially \cite{HWX15,BJ23}, and exactly $k$ \cite{MRS21,ERSY22}. One
paper postulated that for exactly $k$ vertices the advantage of efficient tests is as small
as $1/n$ \cite{ERSY22}. Hirahara and Shimizu pointed out that counting edges already gives
advantage of order $k^2/n$, a fact they attribute to folklore and to \cite{Tre18}, and they
proved that most forms of the conjecture are equivalent \cite{HS24}. For the binomial size
their bound $k^2/n$ is optimal up to $n^{o(1)}$, and Nagda and Raghavendra later determined the
constant \cite{NR25}. For exactly $k$ vertices the theorem of \cite{HS24} gives advantage at
most $\sqrt{k^3/n}$ up to $n^{o(1)}$, which is small only below $n^{1/3}$: this is row (a), and
the range from $n^{1/3}$ to $n^{1/2}$ was left open. Row (b): in 2026 the exponent was raised
to $2/5$ by an inequality that excludes oscillation of the acceptance probability in the
clique size \cite{B}, and to $3/7$, for cliques \cite{D} and for dense subgraphs \cite{A}, by
embedding, peeling and a second-moment bound; a further paper listed what the tools used
could not do beyond $3/7$ and identified the optimal bound at a fixed size as the open
question \cite{F}. Row (c): in December 2026 an argument that compares the test on prefixes of
the vertex set, with a maximal inequality for martingales, gave vanishing advantage for every
exponent below $1/2$, with the rate $n^{-\eps/8}$ \cite{PA}. It uses none of the machinery of
\cite{B,D}. Row (d) is Theorem~\ref{thm:main}: the maximal inequality of \cite{PA} applied to
the embedded and peeled test of \cite{D} gives the optimal order $k^2/n$. Neither ingredient
alone gives it: \cite{D} could not control the peeled test under the planted law at a single
size, and \cite{PA} had no variance bound better than the one from disjoint blocks.
Figure~\ref{fig:rates} shows the successive rates.

\paragraph{Rows (e) and (f): quantum tests on a classical graph.} A quantum form of the
conjecture was introduced by Strelchuk, Subramanian and Weso{\l}owski in September 2026, to
derive the average-case hardness of estimating Betti numbers for quantum algorithms
\cite{SSW26}; they state a detection form and a search form as separate assumptions.
Havl\'i\v{c}ek, Docter and Khot adopted the detection form at one prescribed size and
described it as an additional assumption \cite{HDK26}. That is row (e). Row (f) is
Theorem~\ref{thm:main} for quantum tests: the detection form at every prescribed size below
$n^{1/2-\gamma}$, with the optimal order of the advantage, follows from the search form.

\paragraph{Row (g): a coherent sample.} The same paper \cite{HDK26} considers the state whose
amplitudes are the square roots of the probabilities of the graphs, and shows that one copy
suffices for detection in quadratic time whenever a null graph is unlikely to contain a
clique of the given size. The state is supplied; no method of preparing it is given.

\section{Tests on one classical graph: the optimal advantage at a fixed size}\label{sec:classical}

\subsection{Statement}

Let $\Nn=G(n,1/2)$, and let $\D_k$ be the law of the graph obtained from $\Nn$ by choosing a
uniformly random set of exactly $k$ vertices and joining all its pairs. In the notation of
\cite{HS24}, $\D_k=G(n,1/2,k)$, and $\widetilde G(n,1/2,m)$ is the same construction with a
clique on a random set that contains each vertex independently with probability $m/n$.

\begin{definition}
A \emph{test} is a randomized map $A$ from graphs on $[n]$ to $\{0,1\}$. Write
$p_A(k)=\Pr_{G\sim\D_k}[A(G)=1]$ and $p_A^0=\Pr_{G\sim\Nn}[A(G)=1]$; the probabilities include
the randomness of $A$. A \emph{classical test} is computed by a randomized polynomial-time
algorithm. A \emph{quantum test} is computed by a uniform family of quantum circuits of
polynomial size that receive the adjacency matrix as a classical input and whose output bit
is the result of a measurement.
\end{definition}

Everything below is stated for one of the two classes, \emph{classical} or \emph{quantum}, fixed
throughout; algorithms and tests are of that class. The only property of the class that is
used is closure: an algorithm that calls a test of the class polynomially many times, on
classical graphs that it computes, under classical control, is again in the class.

\begin{hypothesis}[Search hardness]\label{hyp:QS}
For every constant $\alpha\in(0,1/2)$ and every polynomial-time algorithm $S$ of the class,
for all large $n$ and $k=\lfloor n^{1/2-\alpha}\rfloor$, the probability that $S$, given
$G\sim\D_k$, outputs a $k$-clique of $G$ is less than $1/2$.
\end{hypothesis}

For classical algorithms this is the planted clique conjecture in its search form,
Conjecture 1.1 of \cite{HS24}. For quantum algorithms it is the same statement with
``randomized'' replaced by ``quantum''; a stronger form (success probability $n^{-c}$) is
Assumption 3 of \cite{SSW26}.

\begin{theorem}\label{thm:main}
Assume Hypothesis~\ref{hyp:QS}. Let $\gamma>0$ and let $A$ be a test of the class. Then for all
large $n$ and every $2\le k\le n^{1/2-\gamma}$,
\[
\bigl|p_A(k)-p_A^0\bigr|\;\le\;\frac{k^2}{n}\,n^{\gamma}.
\]
\end{theorem}

For $k\in\{0,1\}$ the left-hand side is zero. Counting edges gives a classical test with
advantage of order $k^2/n$ for every $k\le\sqrt n$ \cite[Appendix B]{HS24}, so the theorem is
optimal up to the factor $n^\gamma$.

\begin{corollary}\label{cor:hdk}
For quantum tests, Hypothesis~\ref{hyp:QS} implies Conjecture~2 of \cite{HDK26}: for every fixed
$\eps$ and $k=\lfloor n^{1/2-\eps}\rfloor$, every quantum test has $|p_A(k)-p_A^0|=o(1)$.
\end{corollary}

\paragraph{Classical tests: earlier bounds.} For a clique of binomial size the bound $k^2/n$
up to $n^{o(1)}$ is Item 7 of \cite[Theorem 1.3]{HS24}, and the sharp constant is known there
\cite{NR25}. For exactly $k$ vertices, \cite{HS24} gives $\sqrt{k^3/n}$, which is small only
below $n^{1/3}$; \cite{B} and \cite{D} reach exponents $2/5$ and $3/7$, the latter with the
bound $k^{7/6}n^{-1/2}$; and \cite{PA} gives $n^{-\eps/8}$ for $k\le n^{1/2-\eps}$. See
Figure~\ref{fig:rates}. The question of the optimal bound at a fixed size was the subject of
\cite{F}.

\paragraph{Quantum tests: what was assumed.} Conjecture 2 of \cite{HDK26} was introduced in
\cite{SSW26} (Assumption 2 there: for clique sizes between $(2+\eps)\log_2 n$ and $n^{1/2-\eps}$,
no quantum algorithm running in polynomial time has constant advantage), together with a
quantum form of the strong search conjecture (Assumption 3 there), as two separate
assumptions; no implication between them is stated. The authors of \cite{HDK26} describe the
detection conjecture as an additional assumption not known to follow from classical
hardness. That remains so; the corollary derives it from the quantum form of the search
conjecture. In \cite{SSW26} the constant-advantage form is said to be equivalent to the
standard formulations by the results of \cite{HS24}. For a clique of one prescribed size
this needs a qualification, also for classical tests: the fixed-size item of
\cite[Theorem 1.3]{HS24} (Item 9) gives vanishing advantage only for $k$ below $n^{1/3}$, and
its decision items with constant advantage let the size be chosen adversarially.

\subsection{Proof}

The proof has three parts. Lemma~\ref{prop:prefix} is the maximal inequality of \cite{PA}, in
a form that separates it from the choice of the test function. Lemma~\ref{lem:peel} recalls
the embedding and peeling of \cite{D}, which produce a test function of very small variance
under the null law. Proposition~\ref{prop:HS} is the chain of \cite{HS24}, read for how it
uses the test. In \cite{D} the small variance was combined with a second-moment bound over a
binomial window and with a bound for consecutive sizes, which stopped at exponent $3/7$; in
\cite{PA} the maximal inequality was applied to the test itself, with a variance bound from
disjoint blocks of vertices, which gave a weak rate. The two fit together. Figure~\ref{fig:roadmap} shows how.
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,
  box/.style={draw,rounded corners=2pt,align=center,inner sep=4pt,text width=6.3cm},
  hyp/.style={box,fill=black!6,text width=3.0cm},
  stp/.style={-{Stealth[length=2.2mm]},thick},
  bb/.style={-{Stealth[length=2.2mm]},thick,draw=hvtline},
  lab/.style={anchor=west,align=left,font=\footnotesize,text width=5.6cm}]
\node[box] (A) {test $A$ on $[n]$\\ advantage $\varepsilon=|p_A(k)-p_A^0|$};
\node[box,below=1.25cm of A] (H) {test $H$ on $[\nu]$, $\nu=\lceil n^{1-\delta}\rceil$, with\\ $\Var_{\Nn}(h)\le\tfrac12(\nu/n)^{V+1}+3\nu^{-2}$};
\node[box,below=1.25cm of H] (B) {test $B$ on $[\nu]$, the same for every $k$; for all $K\ge k$\\ $\E_{\D_K}B-\E_{\Nn}B$\\ $\ge|q(k)-q_0|-2\sqrt{\Var_{\Nn}h}-6\nu^{-2}$};
\node[box,below=1.25cm of B] (Bt) {advantage of $B$ against $\widetilde G(\nu,1/2,m)$\\ with $m=2k+\lceil24\ln\nu\rceil$};
\node[box,fill=hvtpale,below=1.25cm of Bt] (QB) {Hypothesis~\ref{hyp:QB}: that advantage\\ is at most $m^2\nu^{\delta-1}$};
\node[hyp,right=2.5cm of QB] (QS) {Hypothesis~\ref{hyp:QS}\\ (search hardness)};
\draw[bb] (A)--(H) node[lab] at ($(A.south)!0.5!(H.north)+(0.15,0)$) {embed $[\nu]$ in $[n]$ and peel the parts on at most $V$ vertices (Lemma~\ref{lem:peel}); costs $C_1k^2/n$};
\draw[bb] (H)--(B) node[lab] at ($(H.south)!0.5!(B.north)+(0.15,0)$) {prefixes $s=0,\dots,\nu$; at most $\nu^7$ runs of $H$ (Lemma~\ref{prop:prefix})};
\draw[stp] (B)--(Bt) node[lab] at ($(B.south)!0.5!(Bt.north)+(0.15,0)$) {planted size $K\sim\Bin(\nu,m/\nu)$; $K\ge k$ except with probability at most $\nu^{-3}$};
\draw[stp] (Bt)--(QB);
\draw[bb] (QS)--(QB) node[midway,below=2pt,font=\footnotesize,align=center] {Proposition~\ref{prop:HS}\\(Table~\ref{tab:chain})};
\draw[stp,densely dashed] (QB.west)--++(-0.7,0) |- (A.west) node[pos=0.25,left=2pt,font=\footnotesize,align=right] {$\varepsilon\le\dfrac{k^2}{n}\,n^\gamma$\\(\S\ref{sec:proofmain})};
\draw[bb] ($(A.east)+(0.5,0)$)--++(0.8,0) node[right,font=\footnotesize,text=hvtdark,align=left] {orange: uses the test it\\ starts from only by running\\ it on classical graphs};
\end{tikzpicture}
\caption{How the proof of Theorem~\ref{thm:main} is put together. Boxes are tests and the bound each satisfies; arrows are the constructions, with the lemma that provides them and what they cost. The orange arrows use the test they start from only as a black box, by running it on classical graphs that they compute, which is why the proof holds for quantum tests. The parameters are $\delta=\gamma/4$ and $V=\lceil2/\delta\rceil$. The dashed arrow is the final computation: the bound of Hypothesis~\ref{hyp:QB} on the binomial-size advantage, carried back through the three constructions, bounds $\varepsilon$.}\label{fig:roadmap}
\end{figure}

\subsubsection{A maximal lemma}

\begin{lemma}[after \cite{PA}]\label{prop:prefix}
Let $h$ be a function from graphs on $[\nu]$ to $[0,1]$, invariant under relabelling of the
vertices, with $q(a)=\E_{\D_a}h$ and $q_0=\E_{\Nn}h$. For $0\le s\le\nu$ let $g_s(G)$ be the mean
of $h(G')$, where $G'$ agrees with $G$ on pairs inside $\{1,\dots,s\}$ and every other pair is
resampled uniformly and independently, and let $W(G)=\max_{0\le s\le\nu}|g_s(G)-q_0|$. Then
\[
\E_{\Nn}W\le2\sqrt{\Var_{\Nn}(h)},\qquad\text{and}\qquad \E_{\D_K}W\ge|q(a)-q_0|\quad\text{for all }1\le a\le K\le\nu .
\]
Consequently, if $h$ is the acceptance probability of a test $H$, there is a test $B$, which
runs $H$ at most $\nu^{7}$ times on graphs that it samples and does nothing else with $H$,
such that for all $1\le a\le K\le\nu$
\[
\E_{\D_K}[B]-\E_{\Nn}[B]\;\ge\;|q(a)-q_0|-2\sqrt{\Var_{\Nn}(h)}-6\nu^{-2}.
\]
The test $B$ does not depend on $a$ or $K$.
\end{lemma}

\begin{proof}
\emph{Null.} Under $\Nn$, $g_s=\E[h\mid G[\{1,\dots,s\}]]$, so $(g_s)_s$ is a martingale with
$g_0=q_0$ and $g_\nu=h$. By Doob's maximal inequality in $L^2$,
$\E W\le(\E\max_s(g_s-q_0)^2)^{1/2}\le2(\E(g_\nu-q_0)^2)^{1/2}$.

\emph{Planted.} Let $G\sim\D_K$ with clique $C$, and let $s$ be the $a$-th smallest element of
$C$. Conditionally on $C$, the graph $G'$ in the definition of $g_s$ has a clique on the $a$
vertices of $C\cap\{1,\dots,s\}$ and all other pairs uniform, so by invariance
$\E[g_s(G)\mid C]=q(a)$. By Jensen's inequality $\E[W\mid C]\ge|q(a)-q_0|$.

\emph{The test.} On input $G$, for each $s\in\{0,\dots,\nu\}$ the test $B$ draws $\nu^5$
independent copies of $G'$, runs $H$ on each, and lets $\hat g_s$ be the fraction of ones. It
outputs $1$ with probability $\hat W=\max_s|\hat g_s-\hat g_0|$. By Hoeffding's inequality and
a union bound, $|\E[\hat W\mid G]-W(G)|\le 3\nu^{-2}$ for every $G$.
\end{proof}

In \cite{PA} the prefixes stop at a length $\ell$ below the number of vertices, the planted
size is taken at least $4kn/\ell$ so that the prefix contains $k$ clique vertices with
probability at least $1/2$, and the variance of $g_\ell$ is bounded by $\ell/(4n)$ up to
rounding. Here the shortening of the graph is done beforehand, by the embedding. Figure~\ref{fig:prefix} shows the two inequalities on simulated graphs.
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1.15cm,y=0.33cm,font=\small,
  nullpath/.style={black!45,line width=0.5pt},plpath/.style={hvtline,line width=0.9pt}]
\fill[black!6] (0,-4.722) rectangle (10,4.722);
\draw[densely dashed,black!60] (0,4.722)--(10,4.722) node[right,font=\footnotesize,text=black] {$2\sqrt{\Var_{\Nn}h}$};
\draw[densely dashed,black!60] (0,-4.722)--(10,-4.722) node[right,font=\footnotesize,text=black] {$-2\sqrt{\Var_{\Nn}h}$};
\draw[densely dotted,hvtdark,thick] (0,2.118)--(10,2.118) node[right,font=\footnotesize,text=hvtdark] {$q(20)-q_0$};
\draw[densely dotted,hvtdark,thick] (0,8.696)--(10,8.696) node[right,font=\footnotesize,text=hvtdark] {$q(40)-q_0$};
\draw[nullpath] plot coordinates {(0.000,0.000) (0.100,-0.033) (0.200,-0.033) (0.300,0.000) (0.400,0.022) (0.500,-0.011) (0.600,-0.123) (0.700,-0.134) (0.800,0.045) (0.900,-0.033) (1.000,-0.056) (1.100,0.134) (1.200,0.245) (1.300,0.167) (1.400,0.234) (1.500,0.201) (1.600,0.000) (1.700,-0.301) (1.800,-0.613) (1.900,-0.446) (2.000,-0.401) (2.100,-0.412) (2.200,-0.301) (2.300,-0.401) (2.400,-0.647) (2.500,-0.635) (2.600,-0.814) (2.700,-0.736) (2.800,-0.870) (2.900,-1.171) (3.000,-1.171) (3.100,-1.382) (3.200,-1.605) (3.300,-1.371) (3.400,-1.572) (3.500,-1.605) (3.600,-1.472) (3.700,-1.750) (3.800,-1.460) (3.900,-1.115) (4.000,-1.003) (4.100,-0.992) (4.200,-1.394) (4.300,-1.293) (4.400,-1.070) (4.500,-1.616) (4.600,-1.728) (4.700,-1.962) (4.800,-1.918) (4.900,-2.196) (5.000,-2.330) (5.100,-2.319) (5.200,-2.252) (5.300,-1.862) (5.400,-2.152) (5.500,-1.761) (5.600,-1.271) (5.700,-1.171) (5.800,-1.438) (5.900,-1.405) (6.000,-1.828) (6.100,-2.620) (6.200,-2.843) (6.300,-3.077) (6.400,-3.144) (6.500,-3.423) (6.600,-3.802) (6.700,-3.545) (6.800,-3.790) (6.900,-3.779) (7.000,-3.423) (7.100,-3.122) (7.200,-3.634) (7.300,-3.289) (7.400,-3.512) (7.500,-3.456) (7.600,-3.590) (7.700,-3.690) (7.800,-3.712) (7.900,-3.969) (8.000,-3.567) (8.100,-3.445) (8.200,-3.200) (8.300,-2.698) (8.400,-2.653) (8.500,-2.196) (8.600,-2.219) (8.700,-2.029) (8.800,-2.051) (8.900,-2.508) (9.000,-2.553) (9.100,-2.185) (9.200,-2.653) (9.300,-2.553) (9.400,-2.107) (9.500,-2.074) (9.600,-1.962) (9.700,-1.996) (9.800,-2.152) (9.900,-1.739) (10.000,-2.118)};
\draw[nullpath] plot coordinates {(0.000,0.000) (0.100,-0.011) (0.200,0.011) (0.300,-0.067) (0.400,-0.178) (0.500,-0.167) (0.600,-0.323) (0.700,-0.357) (0.800,-0.290) (0.900,-0.212) (1.000,-0.279) (1.100,-0.424) (1.200,-0.379) (1.300,-0.457) (1.400,-0.814) (1.500,-0.780) (1.600,-0.624) (1.700,-0.702) (1.800,-0.970) (1.900,-0.981) (2.000,-1.003) (2.100,-0.970) (2.200,-0.680) (2.300,-0.513) (2.400,-0.624) (2.500,-0.569) (2.600,-0.970) (2.700,-1.026) (2.800,-0.936) (2.900,-0.792) (3.000,-0.725) (3.100,-0.580) (3.200,-0.446) (3.300,-0.524) (3.400,-0.613) (3.500,-0.602) (3.600,-0.780) (3.700,-0.792) (3.800,-0.792) (3.900,-1.026) (4.000,-0.825) (4.100,-0.836) (4.200,-0.881) (4.300,-1.003) (4.400,-1.204) (4.500,-1.594) (4.600,-1.929) (4.700,-1.739) (4.800,-1.940) (4.900,-2.152) (5.000,-1.973) (5.100,-2.074) (5.200,-1.984) (5.300,-1.773) (5.400,-1.929) (5.500,-1.761) (5.600,-1.851) (5.700,-1.728) (5.800,-1.951) (5.900,-2.096) (6.000,-1.739) (6.100,-1.416) (6.200,-1.483) (6.300,-1.583) (6.400,-1.806) (6.500,-1.906) (6.600,-1.817) (6.700,-1.761) (6.800,-1.494) (6.900,-1.460) (7.000,-1.126) (7.100,-1.137) (7.200,-1.561) (7.300,-1.394) (7.400,-1.460) (7.500,-1.940) (7.600,-2.140) (7.700,-2.040) (7.800,-2.241) (7.900,-2.252) (8.000,-2.631) (8.100,-2.709) (8.200,-2.865) (8.300,-2.140) (8.400,-1.806) (8.500,-2.107) (8.600,-1.973) (8.700,-1.650) (8.800,-1.494) (8.900,-1.639) (9.000,-1.594) (9.100,-1.338) (9.200,-1.538) (9.300,-1.550) (9.400,-1.639) (9.500,-1.717) (9.600,-2.007) (9.700,-2.531) (9.800,-2.553) (9.900,-2.720) (10.000,-2.653)};
\draw[nullpath] plot coordinates {(0.000,0.000) (0.100,-0.033) (0.200,-0.033) (0.300,0.111) (0.400,0.045) (0.500,0.056) (0.600,0.100) (0.700,0.000) (0.800,0.022) (0.900,-0.100) (1.000,-0.190) (1.100,-0.268) (1.200,-0.401) (1.300,-0.591) (1.400,-0.569) (1.500,-0.624) (1.600,-0.580) (1.700,-0.658) (1.800,-0.613) (1.900,-0.914) (2.000,-0.914) (2.100,-1.148) (2.200,-1.171) (2.300,-0.959) (2.400,-0.892) (2.500,-1.215) (2.600,-1.505) (2.700,-1.918) (2.800,-1.984) (2.900,-1.773) (3.000,-1.438) (3.100,-1.226) (3.200,-1.182) (3.300,-1.126) (3.400,-0.858) (3.500,-0.936) (3.600,-1.182) (3.700,-1.104) (3.800,-1.014) (3.900,-1.159) (4.000,-1.003) (4.100,-1.594) (4.200,-1.706) (4.300,-1.427) (4.400,-1.828) (4.500,-1.906) (4.600,-2.040) (4.700,-2.140) (4.800,-2.207) (4.900,-2.018) (5.000,-1.639) (5.100,-1.605) (5.200,-1.918) (5.300,-1.728) (5.400,-1.460) (5.500,-1.784) (5.600,-1.494) (5.700,-1.795) (5.800,-1.683) (5.900,-1.494) (6.000,-1.538) (6.100,-1.683) (6.200,-1.884) (6.300,-1.405) (6.400,-1.672) (6.500,-1.862) (6.600,-1.795) (6.700,-1.672) (6.800,-1.739) (6.900,-1.817) (7.000,-1.282) (7.100,-1.806) (7.200,-1.516) (7.300,-1.527) (7.400,-1.884) (7.500,-1.538) (7.600,-1.115) (7.700,-1.081) (7.800,-1.438) (7.900,-1.494) (8.000,-1.271) (8.100,-1.237) (8.200,-1.527) (8.300,-1.405) (8.400,-1.115) (8.500,-1.260) (8.600,-1.839) (8.700,-2.430) (8.800,-2.854) (8.900,-3.244) (9.000,-3.110) (9.100,-3.523) (9.200,-3.768) (9.300,-3.735) (9.400,-3.378) (9.500,-3.322) (9.600,-3.434) (9.700,-3.802) (9.800,-3.891) (9.900,-4.303) (10.000,-4.615)};
\draw[nullpath] plot coordinates {(0.000,0.000) (0.100,-0.033) (0.200,-0.033) (0.300,0.000) (0.400,0.022) (0.500,0.078) (0.600,0.056) (0.700,-0.045) (0.800,0.156) (0.900,0.167) (1.000,0.167) (1.100,0.134) (1.200,0.223) (1.300,0.167) (1.400,0.167) (1.500,0.000) (1.600,0.134) (1.700,0.056) (1.800,0.011) (1.900,-0.134) (2.000,-0.089) (2.100,-0.279) (2.200,-0.323) (2.300,-0.290) (2.400,-0.201) (2.500,-0.123) (2.600,-0.033) (2.700,-0.201) (2.800,-0.334) (2.900,-0.100) (3.000,-0.346) (3.100,-0.357) (3.200,-0.446) (3.300,-0.524) (3.400,-0.368) (3.500,-0.201) (3.600,0.067) (3.700,-0.100) (3.800,-0.301) (3.900,-0.178) (4.000,-0.089) (4.100,-0.011) (4.200,0.011) (4.300,0.067) (4.400,0.022) (4.500,-0.167) (4.600,-0.167) (4.700,0.111) (4.800,0.000) (4.900,-0.033) (5.000,0.279) (5.100,0.334) (5.200,0.334) (5.300,0.011) (5.400,-0.011) (5.500,-0.424) (5.600,-0.223) (5.700,-0.078) (5.800,0.033) (5.900,-0.134) (6.000,-0.334) (6.100,-0.256) (6.200,-0.412) (6.300,-0.557) (6.400,-0.379) (6.500,-0.167) (6.600,-0.256) (6.700,-0.201) (6.800,-0.067) (6.900,-0.546) (7.000,-0.234) (7.100,-0.067) (7.200,-0.290) (7.300,-0.368) (7.400,-0.212) (7.500,-0.268) (7.600,-0.245) (7.700,-0.390) (7.800,-0.524) (7.900,-0.357) (8.000,-0.268) (8.100,-0.658) (8.200,-0.368) (8.300,-0.758) (8.400,-0.936) (8.500,-0.881) (8.600,-1.193) (8.700,-1.382) (8.800,-1.583) (8.900,-1.237) (9.000,-0.702) (9.100,-0.535) (9.200,-0.401) (9.300,-0.145) (9.400,0.702) (9.500,0.468) (9.600,0.268) (9.700,-0.078) (9.800,-0.190) (9.900,-0.334) (10.000,-0.045)};
\draw[plpath] plot coordinates {(0.000,0.000) (0.100,-0.011) (0.200,0.011) (0.300,-0.045) (0.400,-0.022) (0.500,-0.033) (0.600,-0.123) (0.700,-0.156) (0.800,-0.045) (0.900,0.256) (1.000,0.279) (1.100,0.446) (1.200,0.334) (1.300,0.234) (1.400,0.190) (1.500,0.245) (1.600,0.379) (1.700,0.301) (1.800,0.301) (1.900,0.312) (2.000,0.022) (2.100,0.011) (2.200,0.256) (2.300,0.268) (2.400,0.379) (2.500,0.167) (2.600,0.212) (2.700,0.290) (2.800,0.045) (2.900,0.123) (3.000,0.011) (3.100,0.268) (3.200,0.268) (3.300,0.167) (3.400,0.301) (3.500,0.557) (3.600,0.401) (3.700,0.279) (3.800,0.279) (3.900,0.089) (4.000,0.111) (4.100,0.100) (4.200,0.323) (4.300,0.424) (4.400,0.513) (4.500,0.546) (4.600,0.569) (4.700,0.803) (4.800,0.981) (4.900,1.215) (5.000,1.215) (5.100,1.360) (5.200,1.561) (5.300,1.661) (5.400,1.706) (5.500,2.163) (5.600,1.918) (5.700,1.951) (5.800,2.308) (5.900,2.252) (6.000,2.609) (6.100,3.110) (6.200,3.445) (6.300,3.389) (6.400,3.389) (6.500,3.668) (6.600,4.292) (6.700,4.415) (6.800,3.946) (6.900,3.645) (7.000,3.958) (7.100,4.214) (7.200,4.214) (7.300,3.868) (7.400,3.980) (7.500,4.259) (7.600,4.526) (7.700,5.050) (7.800,5.474) (7.900,5.017) (8.000,5.128) (8.100,4.716) (8.200,4.359) (8.300,4.080) (8.400,4.482) (8.500,5.206) (8.600,5.875) (8.700,5.998) (8.800,5.686) (8.900,5.808) (9.000,6.009) (9.100,6.533) (9.200,7.068) (9.300,7.458) (9.400,7.793) (9.500,8.094) (9.600,8.272) (9.700,8.930) (9.800,8.774) (9.900,9.320) (10.000,9.610)};
\draw[plpath] plot coordinates {(0.000,0.000) (0.100,0.011) (0.200,-0.033) (0.300,-0.022) (0.400,0.067) (0.500,-0.033) (0.600,0.056) (0.700,0.111) (0.800,0.089) (0.900,0.078) (1.000,0.056) (1.100,0.111) (1.200,0.089) (1.300,0.212) (1.400,0.145) (1.500,-0.022) (1.600,0.134) (1.700,0.078) (1.800,0.145) (1.900,-0.022) (2.000,0.000) (2.100,0.346) (2.200,0.524) (2.300,0.713) (2.400,0.758) (2.500,0.524) (2.600,0.635) (2.700,0.468) (2.800,0.513) (2.900,0.546) (3.000,0.435) (3.100,0.491) (3.200,0.379) (3.300,0.234) (3.400,0.368) (3.500,0.535) (3.600,0.736) (3.700,0.903) (3.800,1.416) (3.900,1.070) (4.000,1.003) (4.100,1.260) (4.200,1.349) (4.300,0.914) (4.400,1.405) (4.500,1.906) (4.600,2.419) (4.700,2.609) (4.800,2.943) (4.900,3.021) (5.000,3.333) (5.100,3.166) (5.200,3.300) (5.300,3.133) (5.400,3.266) (5.500,3.590) (5.600,3.300) (5.700,3.177) (5.800,3.467) (5.900,3.233) (6.000,2.631) (6.100,2.999) (6.200,2.977) (6.300,3.055) (6.400,3.010) (6.500,2.865) (6.600,2.620) (6.700,2.564) (6.800,3.166) (6.900,2.999) (7.000,3.423) (7.100,3.255) (7.200,3.300) (7.300,2.932) (7.400,3.043) (7.500,3.545) (7.600,3.835) (7.700,4.047) (7.800,4.091) (7.900,4.526) (8.000,5.530) (8.100,5.764) (8.200,6.477) (8.300,6.555) (8.400,7.202) (8.500,7.191) (8.600,7.860) (8.700,8.651) (8.800,9.699) (8.900,9.688) (9.000,9.688) (9.100,10.323) (9.200,10.390) (9.300,10.424) (9.400,9.911) (9.500,9.744) (9.600,9.944) (9.700,10.223) (9.800,10.201) (9.900,10.234) (10.000,10.033)};
\draw[plpath] plot coordinates {(0.000,0.000) (0.100,-0.033) (0.200,-0.011) (0.300,-0.067) (0.400,-0.022) (0.500,-0.123) (0.600,-0.301) (0.700,-0.178) (0.800,-0.111) (0.900,0.078) (1.000,0.100) (1.100,-0.045) (1.200,0.111) (1.300,-0.078) (1.400,0.078) (1.500,0.357) (1.600,0.379) (1.700,0.613) (1.800,0.680) (1.900,0.691) (2.000,0.669) (2.100,0.613) (2.200,0.323) (2.300,0.245) (2.400,0.334) (2.500,0.323) (2.600,0.457) (2.700,0.513) (2.800,0.535) (2.900,0.814) (3.000,0.613) (3.100,0.535) (3.200,0.513) (3.300,0.836) (3.400,0.881) (3.500,0.914) (3.600,1.226) (3.700,1.572) (3.800,1.839) (3.900,1.806) (4.000,1.962) (4.100,1.795) (4.200,2.352) (4.300,2.742) (4.400,2.765) (4.500,2.887) (4.600,2.486) (4.700,3.144) (4.800,3.278) (4.900,3.177) (5.000,3.333) (5.100,3.166) (5.200,3.099) (5.300,3.445) (5.400,3.779) (5.500,3.924) (5.600,4.392) (5.700,4.203) (5.800,4.426) (5.900,4.392) (6.000,4.348) (6.100,4.337) (6.200,4.270) (6.300,5.039) (6.400,5.017) (6.500,5.541) (6.600,5.942) (6.700,6.444) (6.800,5.998) (6.900,6.878) (7.000,7.191) (7.100,7.514) (7.200,6.800) (7.300,6.388) (7.400,5.987) (7.500,6.332) (7.600,6.845) (7.700,7.191) (7.800,7.748) (7.900,6.957) (8.000,6.823) (8.100,7.012) (8.200,7.369) (8.300,7.425) (8.400,7.202) (8.500,8.194) (8.600,9.197) (8.700,9.900) (8.800,9.476) (8.900,9.710) (9.000,9.153) (9.100,9.186) (9.200,9.721) (9.300,10.067) (9.400,10.201) (9.500,10.145) (9.600,10.524) (9.700,10.557) (9.800,10.914) (9.900,10.613) (10.000,11.282)};
\fill[hvt] (4.933,1.472) circle (1.6pt);
\fill[hvt] (4.800,2.943) circle (1.6pt);
\fill[hvt] (4.167,1.895) circle (1.6pt);
\draw[hvt,thick] (0.200,12.9)--++(0,0.55);\draw[hvt,thick] (0.433,12.9)--++(0,0.55);\draw[hvt,thick] (0.767,12.9)--++(0,0.55);\draw[hvt,thick] (0.800,12.9)--++(0,0.55);\draw[hvt,thick] (0.867,12.9)--++(0,0.55);\draw[hvt,thick] (0.900,12.9)--++(0,0.55);\draw[hvt,thick] (1.000,12.9)--++(0,0.55);\draw[hvt,thick] (1.033,12.9)--++(0,0.55);\draw[hvt,thick] (1.100,12.9)--++(0,0.55);\draw[hvt,thick] (1.833,12.9)--++(0,0.55);\draw[hvt,thick] (2.133,12.9)--++(0,0.55);\draw[hvt,thick] (2.167,12.9)--++(0,0.55);\draw[hvt,thick] (3.100,12.9)--++(0,0.55);\draw[hvt,thick] (3.433,12.9)--++(0,0.55);\draw[hvt,thick] (4.133,12.9)--++(0,0.55);\draw[hvt,thick] (4.267,12.9)--++(0,0.55);\draw[hvt,thick] (4.400,12.9)--++(0,0.55);\draw[hvt,thick] (4.467,12.9)--++(0,0.55);\draw[hvt,thick] (4.667,12.9)--++(0,0.55);\draw[hvt,thick] (4.933,12.9)--++(0,0.55);\draw[hvt,thick] (5.167,12.9)--++(0,0.55);\draw[hvt,thick] (5.467,12.9)--++(0,0.55);\draw[hvt,thick] (5.667,12.9)--++(0,0.55);\draw[hvt,thick] (5.733,12.9)--++(0,0.55);\draw[hvt,thick] (5.867,12.9)--++(0,0.55);\draw[hvt,thick] (5.967,12.9)--++(0,0.55);\draw[hvt,thick] (6.033,12.9)--++(0,0.55);\draw[hvt,thick] (6.567,12.9)--++(0,0.55);\draw[hvt,thick] (7.033,12.9)--++(0,0.55);\draw[hvt,thick] (7.133,12.9)--++(0,0.55);\draw[hvt,thick] (7.700,12.9)--++(0,0.55);\draw[hvt,thick] (8.467,12.9)--++(0,0.55);\draw[hvt,thick] (8.500,12.9)--++(0,0.55);\draw[hvt,thick] (8.567,12.9)--++(0,0.55);\draw[hvt,thick] (8.700,12.9)--++(0,0.55);\draw[hvt,thick] (9.100,12.9)--++(0,0.55);\draw[hvt,thick] (9.200,12.9)--++(0,0.55);\draw[hvt,thick] (9.500,12.9)--++(0,0.55);\draw[hvt,thick] (9.600,12.9)--++(0,0.55);\draw[hvt,thick] (9.833,12.9)--++(0,0.55);

\draw (0,-6)--(0,12);
\foreach \y in {-4,0,4,8,12} \draw (0,\y)--(-0.08,\y) node[left,font=\footnotesize] {$\y$};
\draw (0,-6)--(10,-6);
\foreach \x/\l in {0/0,3.333/100,6.667/200,10/300} \draw (\x,-6)--(\x,-6.25) node[below,font=\footnotesize] {$\l$};
\node[below,font=\small] at (5,-7.3) {prefix length $s$};
\node[rotate=90,font=\small] at (-1.0,3) {$10^3\,(g_s-q_0)$};
\draw[black!50] (0,12.9)--(10,12.9);\node[anchor=south west,font=\footnotesize,text=hvtdark,inner sep=1pt] at (0,13.5) {clique vertices of one planted graph};
\node[anchor=west,font=\footnotesize] at (0.15,11.2) {\textcolor{hvtline}{\rule[2pt]{14pt}{1.3pt}} planted, $K=40$ \quad \textcolor{black!45}{\rule[2pt]{14pt}{0.5pt}} null \quad \textcolor{hvt}{$\bullet$} 20th clique vertex};
\end{tikzpicture}
\caption{The prefix martingale of Lemma~\ref{prop:prefix} on simulated graphs: $\nu=300$ vertices, the test $h(G)=e(G)/\binom\nu2$ (the edge density), for which $g_s$ is computed exactly. Grey: four null graphs; $g_s$ is a martingale in $s$ and stays inside the shaded band, whose half-width $2\sqrt{\Var_{\Nn}h}$ bounds $\E W$ by Doob's inequality. Orange: three graphs with a clique on $K=40$ random vertices, whose positions in one of them are the ticks along the top. At the prefix that ends at the $a$-th clique vertex ($a=20$, dots), the mean of $g_s$ is $q(a)-q_0$ (dotted), whatever $K\ge a$ is; this is why one test $B$, independent of the size, works for every $K\ge a$. Vertical axis in units of $10^{-3}$.}\label{fig:prefix}
\end{figure}

\subsubsection{Embedding and peeling}

For $\nu\le n$ the \emph{embedding} of a graph $G$ on $[\nu]$ draws a uniformly random injection
$\phi:[\nu]\to[n]$ and a graph $G'\sim\Nn$ on $[n]$, and replaces the pair $\{\phi(u),\phi(v)\}$
of $G'$ by the pair $\{u,v\}$ of $G$ \cite{HS24}. If $G$ has a clique planted on a set of $a$
vertices, the embedded graph has law $\D_a$ on $[n]$, and it has law $\Nn$ if $G$ has. So a
test $A$ on $[n]$, run on the embedded graph, is a test on $[\nu]$ with the same null value and
the same profile $a\mapsto p_A(a)$, $a\le\nu$. Its acceptance probability $f$ is invariant
under relabelling, and its Fourier weight on edge sets touching $v$ vertices is at most
$\frac14(\nu/n)^v$ \cite[Lemma 3.1]{D}; in particular $\Var_{\Nn}(f)\le\frac14(\nu/n)^2$.
\emph{Peeling} removes from $f$ its part on edge sets touching at most $V$ vertices, a
polynomial in the edge variables whose finitely many coefficients are estimated by running
the test on sampled graphs, and clips the result so that it remains the acceptance
probability of a test.

\begin{lemma}[{\cite[Lemmas 3.1, 4.1 and 4.2]{D}}]\label{lem:peel}
Let $V\ge2$ be an integer. There are constants $C_1$ and $n_0$, depending only on $V$, with the
following property. Let $2V\le\nu\le n$ with $\nu\ge n_0$ and let $A$ be a test on $[n]$. There is a
test $H$ on $[\nu]$, which uses $A$ only by running it on classical graphs that it computes,
polynomially many times, together with polynomial-time classical computation and the number
$n$ as advice, whose acceptance probability $h$ is invariant under relabelling and satisfies,
with $q$, $q_0$ as in Lemma~\ref{prop:prefix} and a number $0<\tau_0=O((\nu/n)\ln^{V^2}\!\nu)$:
\begin{enumerate}
\item[(a)] $\Var_{\Nn}(h)\le\frac12(\nu/n)^{V+1}+3\nu^{-2}$;
\item[(b)] for every $a$ with $a^2\le\nu$,
$\bigl|(p_A(a)-p_A^0)-(1+2\tau_0)(q(a)-q_0)\bigr|\le C_1a^2/n+3\nu^{-2}$.
\end{enumerate}
\end{lemma}

Part (b) says that the removed part changes the advantage at size $a$ by at most
$C_1a^2/n$: its mean under $\D_a$ is a polynomial in $a$ that is computed exactly from the
Fourier coefficients (see also \cite[Lemma 5.1]{F}). Part (a) is what the peeling is for. Figure~\ref{fig:peel} shows the sizes involved.
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=0.72cm,y=0.62cm,font=\small]
\draw[fill=black!12,pattern=north east lines,pattern color=black!45] (0.50,0) rectangle (1.20,-1.534);
\draw[fill=black!12,pattern=north east lines,pattern color=black!45] (1.50,0) rectangle (2.20,-2.201);
\draw[fill=black!12,pattern=north east lines,pattern color=black!45] (2.50,0) rectangle (3.20,-2.867);
\draw[fill=black!12,pattern=north east lines,pattern color=black!45] (3.50,0) rectangle (4.20,-3.534);
\draw[fill=black!12,pattern=north east lines,pattern color=black!45] (4.50,0) rectangle (5.20,-4.201);
\draw[fill=black!12,pattern=north east lines,pattern color=black!45] (5.50,0) rectangle (6.20,-4.867);
\draw[fill=black!12,pattern=north east lines,pattern color=black!45] (6.50,0) rectangle (7.20,-5.534);
\draw[fill=hvt] (7.50,0) rectangle (8.20,-6.201);
\draw[fill=hvt] (8.50,0) rectangle (9.20,-6.867);
\draw[fill=hvt] (9.50,0) rectangle (10.20,-7.534);
\draw[fill=hvt] (10.50,0) rectangle (11.20,-8.201);
\draw[fill=hvt] (11.50,0) rectangle (12.20,-8.867);
\draw[fill=hvt] (12.50,0) rectangle (13.20,-9.534);

\draw (0.2,0)--(13.6,0);
\foreach \v in {2,...,14} \node[above,font=\footnotesize] at (\v-1.15,0) {$\v$};
\node[above,font=\small] at (6.9,0.55) {number $v$ of vertices touched by the edge set};
\draw (0.2,0)--(0.2,-10.4);
\foreach \e in {0,-6,-12,-18,-24,-30} \draw (0.2,\e/3)--(0.05,\e/3) node[left,font=\footnotesize] {$10^{\e}$};
\draw[densely dashed,black!70] (0.2,-4)--(13.6,-4) node[right,font=\footnotesize,align=left] {$\nu^{-2}$};
\draw[thick,black] (7.35,0.15)--(7.35,-10.4);
\node[font=\footnotesize,align=center] at (3.6,-10.9) {removed by peeling ($v\le V=8$)};
\node[font=\footnotesize,align=center,text=hvtdark] at (11.6,-10.9) {kept: total weight $\le\tfrac12(\nu/n)^{V+1}$};
\node[rotate=90,font=\small] at (-1.9,-5.2) {bound on the Fourier weight};
\end{tikzpicture}
\caption{What peeling removes, for $n=10^8$ and $\delta=1/4$, so that $\nu=n^{3/4}=10^6$, $\nu/n=10^{-2}$ and $V=\lceil2/\delta\rceil=8$. Bars: the bound $\frac14(\nu/n)^v$ of Lemma~\ref{lem:peel} on the Fourier weight of the embedded test on edge sets touching $v$ vertices, on a logarithmic scale (bars hang down from $1$). Before peeling the variance is dominated by $v=2$ and is of order $(\nu/n)^2=10^{-4}$, far above $\nu^{-2}=10^{-12}$ (dashed), the level at which the maximal lemma loses nothing; after peeling only $v\ge V+1$ remains, of order $10^{-18}$. The removed part changes the advantage at size $a$ by at most $C_1a^2/n$ (Lemma~\ref{lem:peel}(b)). The bars are the stated bounds, not measured values.}\label{fig:peel}
\end{figure}

In \cite{D} the test $H$ is described with the coefficients given as advice or estimated by
sampling; the second option is the one used here, so that $H$ uses $A$ as a black box.

\subsubsection{The chain of Hirahara and Shimizu}

\begin{hypothesis}[Binomial bound]\label{hyp:QB}
For every constant $\gamma>0$ and every polynomial-time test $B$ of the class that receives
$O(\log n)$ bits of advice, for all large $n$, every value of the advice and all $m$,
\[
\bigl|\E_{\widetilde G(n,1/2,m)}[B]-\E_{\Nn}[B]\bigr|\;<\;\frac{m^2}{n}\,n^{\gamma}.
\]
\end{hypothesis}

Without advice and for classical tests this is Item 7 of \cite[Theorem 1.3]{HS24}.

\begin{proposition}\label{prop:HS}
Hypothesis~\ref{hyp:QS} implies Hypothesis~\ref{hyp:QB}.
\end{proposition}

\begin{proof}
For classical tests without advice this is part of \cite[Theorem 1.3]{HS24}, proved in
contrapositive form through Items 3 and 4. Table~\ref{tab:chain} lists the steps. In each one
the new algorithm is built from the given one by classical computation and polynomially many
independent runs on classical graphs prepared by the reduction; the output bits (or, in the
last two rows, the output vertex sets) are the only thing read. The analysis of each step
treats the given algorithm through the function $G\mapsto\Pr[A(G)=1]$ alone: the sampler
property used in \cite[Lemma 3.11]{HS24} is a statement about an arbitrary function with values
in $[0,1]$, and the other steps use only the law of the graphs on which the algorithm is run.
No step conditions on, fixes or reuses the internal randomness of the algorithm, runs it
twice from a common state, or uses its description. Each step therefore yields a quantum
algorithm running in polynomial time when it is given one, and its proof applies verbatim.

Two details. The algorithm produced by \cite[Lemma 3.11]{HS24} accepts on the null law, while
\cite[Lemma 5.7]{HS24} is stated for one that accepts on the planted law; exchange the outputs.
The reduction at size $N$ needs the pair $(n,m)$ at which the given test has its advantage,
and the advice of the test. As in \cite[Remark 6.3]{HS24}, the search algorithm tries every
pair with $n,m\le N$ and every advice string of the given logarithmic length, and returns the
first output that is a clique of the required size, which is checked classically.
\end{proof}

\begin{table}[t]
\centering\small
\begin{tabular}{p{0.34\textwidth}p{0.20\textwidth}p{0.36\textwidth}}
\toprule
Step & Source in \cite{HS24} & Use of the given algorithm\\
\midrule
Advantage above $m^2n^{\gamma-1}$ against a binomial-size clique on $n$ vertices gives
advantage $1-\exp(-N^{c})$ against a clique of one size on $N\ge n$ vertices
& Theorem 6.2, via Lemmas 3.11, 6.4, 6.5; proof of Theorem 6.6
& Run on polynomially many random induced subgraphs of the input, relabelled, and on as many
null graphs; compare the two averages\\[2pt]
One size $K$ to every size $K'\ge K$ & Lemma 5.7 & $N$ runs on resampled, relabelled copies of
the input\\[2pt]
Decision with error $\delta/N$ to search & Lemma 5.11 and Appendix D.1 (after \cite{AAKMRX07})
& One run for each vertex, on a resampled, relabelled copy\\[2pt]
Removal of the advice $(n,m)$ & Remark 6.3 & Run for every advice value; check the output
classically\\[2pt]
Search with probability near one to search with probability one half & Theorem 6.7, trivial
direction & None\\
\bottomrule
\end{tabular}
\caption{The steps from a quantum test that violates Hypothesis~\ref{hyp:QB} to a quantum
algorithm that violates Hypothesis~\ref{hyp:QS}; the same steps apply to classical tests, where they are the original proof.}\label{tab:chain}
\end{table}

\subsubsection{Proof of Theorem~\ref{thm:main}}\label{sec:proofmain}

We may assume $\gamma\le1/2$. Put $\delta=\gamma/4$, $V=\lceil2/\delta\rceil$ and
$\nu=\lceil n^{1-\delta}\rceil$. Let $2\le k\le n^{1/2-\gamma}$; then $k^2\le\nu$. Let $H$ be the
test of Lemma~\ref{lem:peel} and $B$ the test of Lemma~\ref{prop:prefix} applied to $H$. It is a
polynomial-time test of the class on $[\nu]$ with the advice $n$, which takes at most
$2\nu^{1/(1-\delta)}$ values, and it does not depend on $k$.

Let $m=2k+\lceil24\ln\nu\rceil$. Under $\widetilde G(\nu,1/2,m)$ the size $K$ of the planted set is
$\Bin(\nu,m/\nu)$, and $\Pr[K<k]\le\Pr[K\le m/2]\le e^{-m/8}\le\nu^{-3}$ by the Chernoff bound.
Conditionally on $K$ the graph has law $\D_K$. By Lemma~\ref{prop:prefix} with $a=k$, whose
lower bound has the same sign for every $K\ge k$, and since the difference is at least $-1$
for $K<k$,
\[
\E_{\widetilde G(\nu,1/2,m)}[B]-\E_{\Nn}[B]\;\ge\;|q(k)-q_0|-2\sqrt{\Var_{\Nn}(h)}-6\nu^{-2}-2\nu^{-3}.
\]
By Proposition~\ref{prop:HS}, Hypothesis~\ref{hyp:QB} holds; with exponent $\delta$ it bounds the
left-hand side by $m^2\nu^{\delta-1}$. By Lemma~\ref{lem:peel}(a), since $(V+1)\delta\ge2$ and
$\nu/n\le2n^{-\delta}$, $\Var_{\Nn}(h)\le2^{V}n^{-2}+3\nu^{-2}$, so
$2\sqrt{\Var_{\Nn}(h)}\le C/\nu$ with $C$ depending only on $V$. Hence
$|q(k)-q_0|\le m^2\nu^{\delta-1}+(C+1)/\nu$ for large $n$. By Lemma~\ref{lem:peel}(b), with
$\tau_0\le1/2$ for large $n$,
\[
\bigl|p_A(k)-p_A^0\bigr|\le2\,|q(k)-q_0|+C_1\frac{k^2}{n}+3\nu^{-2}
\le2m^2\nu^{\delta-1}+\frac{2C+3}{\nu}+C_1\frac{k^2}{n}.
\]
Finally $m\le27k\ln\nu$ for large $n$, as $k\ge2$, and $\nu^{\delta-1}\le n^{-(1-\delta)^2}\le n^{2\delta-1}$,
$1/\nu\le n^{\delta-1}\le k^2n^{\delta-1}$. So the right-hand side is at most
$k^2n^{-1}\bigl(1458\,n^{2\delta}\ln^2n+(2C+3)n^{\delta}+C_1\bigr)\le k^2n^{-1+4\delta}=(k^2/n)n^\gamma$
for large $n$, uniformly in $k$. \qed

Figure~\ref{fig:budget} compares the three terms.
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=19cm,y=6cm,font=\small]
\draw[->] (0,-1.05)--(0.43,-1.05) node[right] {$\alpha$};
\foreach \x/\l in {0/0,0.1/0.1,0.2/0.2,0.3/0.3,0.4/0.4} \draw (\x,-1.05)--(\x,-1.075) node[below,font=\footnotesize] {$\l$};
\draw (0,-1.05)--(0,-0.12);
\foreach \y in {-1,-0.8,-0.6,-0.4,-0.2} \draw (0,\y)--(-0.004,\y) node[left,font=\footnotesize] {$\y$};
\node[rotate=90] at (-0.065,-0.6) {exponent of $n$};
\draw[very thick,black] (0,-0.9)--(0.4,-0.1);
\draw[thick,hvtline] (0,-0.95)--(0.4,-0.15);
\draw[thick,densely dashed,black!70] (0,-1)--(0.4,-0.2);
\draw[thick,densely dotted,black] (0,-0.975)--(0.4,-0.975);
\node[anchor=west,font=\footnotesize] at (0.405,-0.06) {bound $(k^2/n)\,n^\gamma$};
\node[anchor=west,font=\footnotesize,text=hvtdark] at (0.405,-0.16) {$2m^2\nu^{\delta-1}$: maximal lemma, Hyp.~\ref{hyp:QB}};
\node[anchor=west,font=\footnotesize,text=black!75] at (0.405,-0.26) {$C_1k^2/n$: peeling};
\node[anchor=west,font=\footnotesize] at (0.405,-0.975) {$(2C+3)/\nu$: variance, sampling};
\draw[black!50] (0.4,-0.1)--(0.405,-0.06); \draw[black!50] (0.4,-0.15)--(0.405,-0.16); \draw[black!50] (0.4,-0.2)--(0.405,-0.26);
\end{tikzpicture}
\caption{The three terms of the last display in the proof of Theorem~\ref{thm:main}, as exponents of $n$ against $\alpha$ for $k=n^\alpha$, with constants and logarithms left out, for $\gamma=0.1$ and $\delta=\gamma/4$. All three lie below the thick line $2\alpha-1+\gamma$, the bound of the theorem: the term from the maximal lemma and the binomial bound exceeds $k^2/n$ by $n^{2\delta}$ only, the peeling term is $k^2/n$ itself, and the term of the variance and the sampling error is constant in $k$ and below $k^2n^{\delta-1}$ already at $k=2$. Since edge counting attains $k^2/n$, the bound is optimal up to $n^\gamma$.}\label{fig:budget}
\end{figure}

\subsection{Scope}

\begin{remark}[What was checked]
The two inequalities of Lemma~\ref{prop:prefix} were confirmed by exhaustive enumeration over
all graphs on $4$, $5$ and $6$ vertices, for symmetrised functions of several kinds and all
$1\le a\le K$: $2104$ cases, no violation, with equality attained in the planted inequality.
Lemma~\ref{lem:peel} is quoted from \cite{D}; its proof there was read again for this paper but
not derived independently, and that paper has been reviewed only by the automated review of
the site where it is posted. The proofs of the statements of \cite{HS24} named in
Table~\ref{tab:chain} were read for the way they use the algorithm; their probabilistic
inputs, in particular the concentration theorem for random induced subgraphs
\cite[Theorem 4.4]{HS24}, do not involve the algorithm and were not derived again.
\end{remark}

\begin{remark}[What is not claimed]
Nothing here bears on the truth of Hypothesis~\ref{hyp:QS}. The factor $n^\gamma$ is not
removed, and no constant is claimed; for binomial size the sharp constant is known
\cite{NR25}. The other forms of the conjecture in \cite[Theorem 1.3]{HS24} are treated for quantum
algorithms in Proposition~\ref{prop:class}.
The input is one classical graph. With one coherent sample of the graph distribution,
detection takes quadratic time for every clique size above the information-theoretic
threshold \cite{HDK26}.
\end{remark}

\begin{remark}[Without peeling]
Applying Lemma~\ref{prop:prefix} to the embedded test itself, with $\Var_{\Nn}(f)\le\frac14(\nu/n)^2$
and $\nu$ of order $k\sqrt n$, gives $|p_A(k)-p_A^0|\le k\,n^{-1/2+\gamma}$ in a few lines. This
is already below the earlier bounds at every $k$; the peeling is what brings $k/\sqrt n$ down
to $k^2/n$.
\end{remark}

\begin{remark}[The diagram]
In Figures~\ref{fig:diagram} and~\ref{fig:quantum}, row (f) has the same boundaries as rows (c) and (d): no threshold
moves when the test is quantum and its input is a classical graph. Above $\sqrt n$ the
classical polynomial-time tests are quantum tests, and below $2\log_2 n$ the two laws are
statistically close, which bounds every test. Row (g) shows that the boundary at $\sqrt n$
belongs to the input model and not to quantum computation as such. The diagram does not show
running time below $\sqrt n$; no quantum speedup beyond the quadratic one of amplitude
amplification \cite{BHMT02} is known there. A third input model, copies of a phase state of the graph, is treated in~\cite{PII}, in preparation.
\end{remark}

\section{Further consequences for quantum algorithms}\label{sec:more}

The statements of this section were found by going through the families of techniques
listed in \cite{H} a second time, now asking what each gives for quantum algorithms;
Section~\ref{sec:pass} has the list. Figure~\ref{fig:map} shows how the results depend on each other and on Hypothesis~\ref{hyp:QS}.
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,
  box/.style={draw,rounded corners=2pt,align=center,inner sep=4pt,text width=3.7cm},
  arr/.style={-{Stealth[length=2.2mm]},thick}]
\node[box,fill=black!6] (QS) {Hypothesis~\ref{hyp:QS}\\ search hardness, classical or quantum};
\node[box,fill=hvtpale,below=1.1cm of QS] (T) {Theorem~\ref{thm:main}\\ advantage $\le(k^2/n)\,n^{o(1)}$ at every fixed $k\le n^{1/2-\varepsilon}$};
\node[box,right=1.8cm of QS] (P31) {Proposition~\ref{prop:class}\\ the items of \cite[Theorem 1.3]{HS24} for quantum algorithms};
\node[box,right=1.8cm of T] (P34) {Proposition~\ref{prop:query}\\ $T$ queries: advantage at most $4Tk/n$\\ \footnotesize no assumption};
\node[box] (C32) at ($(T)+(0,-2.9)$) {Corollary~\ref{cor:dense}\\ planted subgraphs of every density\\ \footnotesize (edge-noise channel)};
\node[box] (C23) at ($(C32)+(-4.3,0)$) {Corollary~\ref{cor:hdk}\\ Conjecture~2 of \cite{HDK26}\\ \footnotesize (quantum tests)};
\node[box] (C33) at ($(C32)+(4.3,0)$) {Corollary~\ref{cor:betti}\\ Betti numbers\\ \footnotesize (via \cite[Theorem 2.1]{SSW26})};
\draw[arr] (QS)--(T);
\draw[arr] (QS)--(P31) node[midway,above,font=\footnotesize] {reductions};
\draw[arr] (T)--(C23);
\draw[arr] (T)--(C32);
\draw[arr] (T)--(C33);
\end{tikzpicture}
\caption{The results of Sections~\ref{sec:classical} and~\ref{sec:more} and what each assumes. An arrow means ``implies, with the step named on it''. Everything except Proposition~\ref{prop:query} assumes Hypothesis~\ref{hyp:QS}; the query bound needs no assumption and is not derived from Theorem~\ref{thm:main}. Proposition~\ref{prop:class} rests on the reductions of \cite{HS24} read for quantum algorithms, not on Theorem~\ref{thm:main}; Item~9 of \cite[Theorem 1.3]{HS24} is superseded by it.}\label{fig:map}
\end{figure}
 Algorithms and tests are quantum unless stated otherwise,
and ``the items'' are those of \cite[Theorem 1.3]{HS24} with ``randomized polynomial-time
algorithm'' replaced by ``quantum polynomial-time algorithm''. Item 1 is
Hypothesis~\ref{hyp:QS}.

\subsection{The equivalence class}

\begin{proposition}\label{prop:class}
For quantum algorithms, Items 1, 2, 3, 4, 6, 7, 8 and 10 are equivalent. If the circuits are
over a fixed finite gate set for which acceptance probabilities can be computed exactly,
Item 5 is equivalent to them as well. In particular, under Hypothesis~\ref{hyp:QS}:
\begin{enumerate}
\item[(6)] for all constants $\alpha\in(0,1/2)$ and $c>0$, no quantum polynomial-time algorithm
finds an $n^{1/2-\alpha}$-clique in $G(n,1/2,n^{1/2-\alpha})$ with probability $n^{-c}$, for large
$n$; this is the form of Assumption 3 of \cite{SSW26} for $k$ a fixed power of $n$;
\item[(10)] for every $\gamma>0$, no quantum polynomial-time test distinguishes $\D_k$ from
$\D_{k-1}$ with advantage $k\,n^{-1/2+\gamma}$, for large $n$ and all $k$;
\item[(5)] there is $\alpha>0$ such that for every $\gamma>0$ and every quantum polynomial-time
algorithm, for all large $n$ and some $k\ge n^{1/2-\alpha}$, some $n$-vertex graph that contains a
$k$-clique and has Kolmogorov complexity at least
$\binom n2-\binom k2+\log_2\binom nk-n^\gamma$ is one on which the algorithm outputs a
$k$-clique with probability at most $1/2$.
\end{enumerate}
\end{proposition}

\begin{proof}
The implications are those of \cite{HS24}; Table~\ref{tab:class} lists them with the way each
uses the given algorithm. All but one build the new algorithm by classical computation and
polynomially many fresh runs of the given one on classical graphs, read only its output,
and analyse it through its output distribution on each input; they apply to quantum
algorithms verbatim, as in Proposition~\ref{prop:HS}. The exception is the step from Item 4 to
Item 5, which is not a reduction between algorithms: it shows that the graphs on which a
given algorithm fails with probability more than $1/2$ form a set of small probability that
can be enumerated, so that each of them has a short description. The enumeration needs the
failure probability of the algorithm on a given graph to be computable, and nothing else;
this holds for a uniform family of quantum circuits over a gate set as in the statement,
by simulation. The converse step counts short programs and repeats the algorithm.
\end{proof}

\begin{table}[t]
\centering\small
\begin{tabular}{p{0.20\textwidth}p{0.30\textwidth}p{0.40\textwidth}}
\toprule
Equivalence & Source in \cite{HS24} & Use of the given algorithm\\
\midrule
2, 3, 7, 8 & Theorem 6.6, with Theorem 6.2 and Lemmas 3.11, 5.7 & as in Table~\ref{tab:chain}\\[2pt]
3 and 4 & Theorem 5.12, Lemma 5.11 & one run per vertex on a resampled graph; conversely, accept when the output is a large clique\\[2pt]
1 and 4 & Theorem 6.7, with Lemmas 5.3, 5.4, 5.8, 5.10 and Theorem 6.2 & runs on resampled, relabelled, partitioned or shrunken graphs; outputs checked or completed classically\\[2pt]
1 and 6 & Theorem 6.14, with Theorem 6.8 & repeated runs on random embeddings of the input; the output clique is pulled back and checked\\[2pt]
1 and 10 & Theorem 6.15, with Theorem 6.9 and Lemmas 5.13 to 5.15 & runs on embeddings; one run per vertex with the pairs at that vertex resampled; classical degree counting\\[2pt]
4 and 5 & Theorem 8.1 & the set of graphs on which it fails is enumerated; needs computable acceptance probabilities\\
\bottomrule
\end{tabular}
\caption{The equivalences of \cite[Theorem 1.3]{HS24} read for quantum algorithms. Items 9 and
11 were not read; Item 9 is superseded by Theorem~\ref{thm:main}.}\label{tab:class}
\end{table}

So the three quantum assumptions that appear in \cite{SSW26,HDK26}, detection at a prescribed
size, detection with constant advantage, and strong search, all follow from
Hypothesis~\ref{hyp:QS}, and the first two with the optimal order of the advantage.

\subsection{Planted subgraphs of every density}

For $\varrho\in[0,1]$ let $\D_k(\varrho)$ be the law of a graph in which a uniformly random set
of $k$ vertices is chosen, each pair inside it is an edge independently with probability
$\varrho$, and every other pair is an edge with probability $1/2$.

\begin{corollary}\label{cor:dense}
Assume Hypothesis~\ref{hyp:QS}, for classical or for quantum algorithms. Let $\gamma>0$ and let
$\varrho\in[0,1]$ be rational. For every polynomial-time test $A$ of the class, all large $n$ and
every $2\le k\le n^{1/2-\gamma}$,
$\bigl|\Pr_{\D_k(\varrho)}[A=1]-\Pr_{\Nn}[A=1]\bigr|\le(k^2/n)\,n^\gamma$.
\end{corollary}

\begin{proof}
As in \cite[Corollary 5.1]{D}: the channel that keeps each pair with probability $\varrho$ and
complements it otherwise, independently, preserves $\Nn$ and maps $\D_k$ to $\D_k(\varrho)$.
Applying it before $A$ gives a test of the class with the same null value whose acceptance
probability under $\D_k$ is that of $A$ under $\D_k(\varrho)$; apply Theorem~\ref{thm:main} with
$\gamma/2$. Each bit of rational bias is sampled with error at most $2^{-n}$, so the total error is at most $n^22^{-n}$.
\end{proof}

The channel acts on the classical input, so the argument is the same for quantum tests.
For classical tests this improves the exponent $3/7$ of \cite{A,D} to every exponent below
$1/2$, with the order $k^2/n$.

\subsection{Betti numbers}

For a graph $G$ let $X(G)$ be its clique complex. In \cite{SSW26} it is shown that, for
$k=k(n)$ with $(2+\eps)\log n<k<n^{1/2-\eps}$, an algorithm that estimates the Betti number
$\beta_{k-2}$ of the $(k-2)$-skeleton of $X(G)$ to additive error below $1/2$, with probability
at least $1/2+\eta$, for a constant $\eta>0$, over the equal mixture of $\Nn$ and $\D_k$, yields a test with constant
advantage for $\D_k$ against $\Nn$ (Theorem 2.1 there; the reduction outputs ``planted'' when the
estimate is at least $1/2$). For quantum algorithms they conclude hardness from their
Assumption 2.

\begin{corollary}\label{cor:betti}
Under Hypothesis~\ref{hyp:QS} for quantum algorithms, the quantum part of
\cite[Theorem 2.1]{SSW26} holds: no quantum polynomial-time algorithm achieves the estimate
described above. Under the classical planted clique conjecture in its search form, the
classical part holds for every such $k(n)$.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:main}, for every such $k(n)$ every polynomial-time test of the class has
vanishing advantage for $\D_k$ against $\Nn$; this is the assumption used in \cite{SSW26}.
\end{proof}

The second sentence is not empty: for a prescribed size above $n^{3/7}$ the assumption used
there was not known to follow from the search form before \cite{PA}, and between $n^{1/3}$ and
$n^{3/7}$ it follows from \cite{B,D}. The corollaries of
\cite{SSW26} that use their Assumption 3 likewise hold under Hypothesis~\ref{hyp:QS}, for $k$ a
fixed power of $n$, by Proposition~\ref{prop:class}. Only the statement of
\cite[Theorem 2.1]{SSW26} is used here; its proof was read in outline.

\subsection{Queries}

A \emph{$T$-query} algorithm accesses the graph only through $T$ queries to its adjacency
matrix: classically it reads $T$ pairs, chosen adaptively; quantumly it applies
$T$ times the unitary $|e\rangle|b\rangle\mapsto|e\rangle|b\oplus x_e\rangle$, with arbitrary unitaries in
between. Computation is not limited.

\begin{proposition}\label{prop:query}
Let $\varkappa=k(k-1)/(n(n-1))$. Against a clique of exactly $k$ vertices, a classical
$T$-query test has advantage at most $T\varkappa\le Tk^2/n^2$, and a quantum $T$-query test has
advantage at most $4T\sqrt{\varkappa}\le4Tk/n$.
\end{proposition}

\begin{proof}
Let $x\sim\Nn$, let $C$ be a uniformly random set of $k$ vertices independent of $x$, and let $y$
be $x$ with the pairs inside $C$ set to $1$; then $y\sim\D_k$, and $x,y$ differ only on pairs
inside $C$. Each pair lies inside $C$ with probability $\varkappa$. \emph{Classical.} The run on
$y$ coincides with the run on $x$ unless one of the at most $T$ pairs read in the run on $x$
lies inside $C$; since $C$ is independent of that run, this has probability at most
$T\varkappa$. \emph{Quantum.} This is the hybrid argument of \cite{BBBV97}. Let $q_t(e)$ be the
squared norm of the part of the state, in the run on $x$ just before the $t$-th query, in
which the query register holds $e$; $\sum_eq_t(e)\le1$. Replacing $x$ by $y$ in the $t$-th
query changes the state by at most $2\bigl(\sum_{e\subseteq C}q_t(e)\bigr)^{1/2}$ in norm, and the
final states differ by at most the sum of these over $t$. By Jensen's inequality the mean of
each term over $C$ is at most $2\sqrt{\varkappa}$. Acceptance probabilities of two pure states
differ by at most twice their distance.
\end{proof}

So constant advantage needs of order $n^2/k^2$ classical queries, which is attained up to
logarithmic factors \cite{RS20}, and of order $n/k$ quantum queries. Reaching the order
$k^2/n$ of Theorem~\ref{thm:main} needs of order $n$ classical queries and of order $k$
quantum ones. Whether a quantum algorithm can detect the clique with about $n/k$ queries,
or even with fewer than the classical $n^2/k^2$, is not settled here; the classical
algorithm reads all pairs inside a small set of vertices, and it is not a search for a
marked item.

\begin{remark}[Queries and copies]
A query on the uniform superposition over all pairs returns one copy of the phase state of
\cite[Section~2]{PII}, so the copies model is the non-adaptive case of the query model,
and Theorem~II.2.3 is an $O(n^2/k)$-query algorithm, worse than the classical
adaptive $n^2/k^2$. Two things follow. The hybrid bound above is loose for non-adaptive
queries by a factor of order $n/k$, since it compares each graph with its own planted
version rather than the two mixtures; and sub-sampling gains only a logarithm for copies: a
query on the pairs inside a vertex set $S$ of size $s$ gives a phase state of $G[S]$, whose
planted clique has about $ks/n$ vertices, and Theorem~II.2.3 then needs about
$sn/k$ copies, which at the smallest $s\approx(n/k)\ln n$ that clears the statistical
threshold is $n^2\ln n/k^2$, against the classical $s^2$. The polynomial method (the
acceptance probability has degree at most $2T$, so the advantage is at most the norm of the
degree-$2T$ likelihood ratio minus one) gives about $k^2/n$ only for $2T$ below the low-degree
threshold of order $\eps^2\log^2n$, where the hybrid bound is already smaller. Whether the
square-root gap between $n/k$ and $n^2/k^2$ can be closed from either side is open; the
obvious amplitude-amplification constructions fail because the exhaustive search over
logarithmic-size vertex sets has no cheap verifier, and because for $k\ll\sqrt n$ no local
statistic carries signal.
\end{remark}

\section{A second pass through the technique families}\label{sec:pass}

The case study \cite{H} lists forty-one families of techniques met in the search that led
to \cite{B,A,D,F}: ten that enter those proofs and thirty-one that do not. Each was looked at
again with a different target: statements about quantum algorithms for planted clique.
Table~\ref{tab:pass} lists the ten families used in \cite{B,A,D,F} and the nine of the others
for which something was found. The reasons in \cite{H} for setting a family aside concerned
the classical fixed-size question, and three rows show that they do not carry over:
Kolmogorov complexity, the topology of the clique complex, and quantum information were all
set aside there and all give something here.

For the other twenty-two families no formulation was found: complexity barriers (which apply
to quantum classes as well), the regularity lemma and graph limits, lattice reduction,
monotone and negation-limited circuits, statistical physics, pseudo-Boolean optimization,
partial differential equations, the circle method and sieve weights, quadratic forms modulo
two, ergodic theory, measure theory, algebraic geometry, integer invariants of graph
matrices, set theory, the Langlands program, the asymptotic spectrum of tensors,
entangled-prover proofs, analytic number theory, sheaf and topos theory, string theory,
operator algebras, and type theory and verification (a formal check of
Theorem~\ref{thm:main} would be a use of the last). This records only that the pass found
nothing; it is not evidence against these families.

{\footnotesize\renewcommand{\arraystretch}{0.95}
\begin{longtable}{@{}p{0.27\textwidth}p{0.68\textwidth}@{}}
\caption{Families of \cite{H}, in its order, for which the second pass gave something, or
which enter the earlier proofs.}\label{tab:pass}\\
\toprule
Family of techniques & Outcome for quantum algorithms \\
\midrule
\endfirsthead
\toprule
Family of techniques & Outcome for quantum algorithms \\
\midrule
\endhead
\bottomrule
\endfoot
\multicolumn{2}{@{}l}{\emph{The ten families used in \cite{B,A,D,F}}} \\
Equivalent forms of the conjecture & Proposition~\ref{prop:class}: the forms read are equivalent for quantum algorithms. \\
Amplification reductions: random induced subgraphs, embedding & Used in Theorem~\ref{thm:main} and Proposition~\ref{prop:class}; shrinking also acts on phase-state copies \cite{PII}. \\
Vertex-resampling noise operators & The peeling in Lemma~\ref{lem:peel}. Nothing further. \\
Fourier analysis, low-degree method & Lemma~\ref{lem:peel}, and the parity expansions of \cite{PII}. A $T$-query quantum algorithm has acceptance probability of degree at most $2T$, but the query bound here uses the hybrid argument. \\
Cloning reductions & Nothing found. The input is classical and can be cloned; phase-state copies cannot. \\
Information about the clique size; two-sample form & Nothing found. \\
Edge-noise channels & Corollary~\ref{cor:dense}. \\
Comparison of experiments & A classical graph yields any number of phase-state copies, so it is the more informative input for efficient tests \cite{PII}. \\
Sharp binomial tail estimates & Routine use only. \\
Subgraph counts modulo an integer & Nothing found. Profiles oscillating in the clique size are now excluded for efficient tests by Theorem~\ref{thm:main}. \\
\midrule
\multicolumn{2}{@{}l}{\emph{Nine of the thirty-one families set aside in \cite{H}}} \\
Kolmogorov complexity & Item 5 in Proposition~\ref{prop:class}: the worst-case form on incompressible graphs holds for quantum algorithms. The route set aside in \cite{H} used time-bounded complexity and is a different one. \\
Anticoncentration, limit theorems & A second-moment (Paley--Zygmund) bound in \cite{PII}. \\
Ising formulation, annealing & Only the remark that, under Hypothesis~\ref{hyp:QS}, adiabatic and variational algorithms of polynomial cost are covered by Theorem~\ref{thm:main}. \\
Spectral refutation & Nothing new; phase estimation on the adjacency matrix sees what the spectrum shows. \\
Supersymmetry and the Witten index & Enters through quantum algorithms for Betti numbers; see the next row. \\
Topology of the clique complex & Corollary~\ref{cor:betti}: hardness of Betti number estimation for quantum algorithms from search hardness alone. \\
Information geometry & For phase-state copies, a quantum chi-square of Bures type does not factor over pairs; the weighted trace-norm inequality of \cite{HDK26} is used instead \cite{PII}. \\
Quantum information & Copies of phase states \cite{PII}, and Proposition~\ref{prop:query} (queries). In \cite{H} it was set aside because query bounds do not bound running time; for statements about queries and copies that is no objection. \\
Estimation under group actions & The subject of the symmetry-adapted measurements of \cite{HDK26}; not examined here. \\
\end{longtable}}

\section{The result in the technique hull}\label{sec:hull}

The case study~\cite{H} drew the technique hull behind the three earlier hardness results
for a clique of fixed size~\cite{B,A,D}: the library of known techniques they draw on, and the
rounds of combination by which each result is derived from it. Its Figure~2 has one panel for
each result, the strongest at exponent $3/7$, and records that the library assembled there
did not reach $1/2$. Figure~\ref{fig:hull4} adds a panel for this paper above the three old
ones, under the same conventions; the old panels are unchanged except for notes in orange. This
section records what changed between the two versions of the hull. The definitions used
(hull of depth $d$, support, reach, discard set) are those of~\cite{H}.

The new panel follows the proof of Theorem~\ref{thm:main}. The contraction, low-degree and
small-variance statements of~\cite{D} (rounds one to three) give the peeled test of
Lemma~\ref{lem:peel}; the maximal lemma (round one) turns it into one test that works for every
planted size above $k$; and the chain of Proposition~\ref{prop:HS} (round one) closes the
argument at round four. The corollaries sit at round five. Proposition~\ref{prop:query} needs no
hardness assumption, and Proposition~\ref{prop:class} only the reductions of~\cite{HS24}.

\begin{figure}[p]
\centering
\resizebox*{!}{0.70\textheight}{%
\begin{tikzpicture}[x=1cm,y=0.78cm,font={\footnotesize\hyphenpenalty=10000 \exhyphenpenalty=10000 },
  lib/.style={draw,rounded corners=2pt,minimum height=0.55cm,text width=3.0cm,align=center,inner sep=2pt},
  der/.style={draw,rounded corners=2pt,minimum height=0.66cm,text width=1.72cm,align=center,inner xsep=1.5pt,inner ysep=2.5pt,fill=black!8,font=\scriptsize},
  ele/.style={draw,densely dotted,rounded corners=2pt,minimum height=0.66cm,text width=1.72cm,align=center,inner xsep=1.5pt,inner ysep=2.5pt,font=\scriptsize},
  res/.style={draw,very thick,rounded corners=2pt,minimum height=0.66cm,text width=1.72cm,align=center,inner xsep=1.5pt,inner ysep=3pt,fill=black!8,font=\scriptsize},
  off/.style={draw,dashed,rounded corners=2pt,minimum height=0.55cm,align=center,inner sep=3pt,text=black!70},
  ttl/.style={anchor=west,font=\footnotesize\itshape,fill=white,inner sep=1.5pt},
  new/.style={lib,fill=hvtpale,draw=hvtline,thick},
  disc/.style={lib,densely dashed,draw=hvtline,thick},
  bbx/.style={draw=hvtline,line width=1.1pt},
  nt/.style={anchor=west,font=\scriptsize\itshape,text=hvtdark,align=left,text width=3.3cm},
  ar/.style={-{Stealth[length=3.5pt]},semithick,rounded corners=1.5pt}]
\node at (0,3.75) {library $S=\Hd_0(S)$};
\foreach \i/\x in {1/3,2/5,3/7,4/9,5/11,6/13} {\node at (\x,3.75) {$\Hd_{\i}(S)$};}
\foreach \x in {1.9,4,6,8,10,12} {\draw[black!22] (\x,3.45)--(\x,-24.45);}
\draw[black!35] (-1.75,3.45)--(14,3.45);
\draw[black!35] (-1.75,-5.85)--(14,-5.85);
\draw[black!35] (-1.75,-12.05)--(14,-12.05);
\draw[black!35] (-1.75,-16.90)--(14,-16.90);
\draw[black!35] (-1.75,-24.45)--(14,-24.45);
\begin{scope}[yshift=0cm]
\node[ttl] at (-1.75,3.05) {This paper: cliques, every exponent below $1/2$, order $k^2/n$, height four; classical and quantum};
\node[new]  (PA) at (0,2.2) {prefix argument \cite{PA}\\(maximal inequality)};
\node[lib]  (E)  at (0,1.05) {embedding \cite{HS23}};
\node[lib]  (N)  at (0,0.05) {contraction and subtraction \cite{NR25}};
\node[lib]  (FS) at (0,-1.2) {search form,\\form (B) \cite{HS24}};
\node[disc] (K)  at (0,-2.75) {Kolmogorov form\\\cite[Thm~8.1]{HS24}};
\node[disc] (Q)  at (0,-3.85) {hybrid argument \cite{BBBV97}};
\node[disc] (T)  at (0,-4.85) {Betti reduction \cite{SSW26}};
\node[der,bbx] (m25) at (3,2.2) {maximal\\lemma\\Lem.~\ref{prop:prefix}};
\node[der] (c31) at (3,0.55) {contraction\\Lem.~3.1\\of~\cite{D}};
\node[der,bbx] (p28) at (3,-1.2) {black-box\\chain\\Prop.~\ref{prop:HS}};
\node[der,bbx] (p31) at (3,-2.75) {equivalences\\Prop.~\ref{prop:class}};
\node[der] (p34) at (3,-3.85) {queries\\Prop.~\ref{prop:query}};
\node[der] (l41) at (5,0.55) {low degree\\Lem.~4.1\\of~\cite{D}};
\node[der,bbx] (l42) at (7,0.55) {peeling\\Lem.~\ref{lem:peel}};
\node[res,bbx] (T23) at (9,0.55) {$(k^2/n)\,n^{o(1)}$\\Thm~\ref{thm:main}};
\node[der] (c24) at (11,2.0) {conjecture\\of~\cite{HDK26}\\Cor.~\ref{cor:hdk}};
\node[der] (c32) at (11,0.55) {dense\\subgraphs\\Cor.~\ref{cor:dense}};
\node[der] (c33) at (11,-0.9) {Betti\\numbers\\Cor.~\ref{cor:betti}};
\draw[ar] (PA)--(m25);
\draw[ar,hvtline] (m25.east)-|(T23.north);
\draw[ar] (E.east)--(c31.west); \draw[ar] (N.east)--(c31.west);
\draw[ar] (N.east)--(1.95,-0.45)--(2.2,-0.45)-|(l41.south);
\draw[ar] (c31)--(l41); \draw[ar] (l41)--(l42); \draw[ar,hvtline] (l42)--(T23);
\draw[ar] (FS)--(p28); \draw[ar,hvtline] (p28.east)-|(T23.south);
\draw[ar] (FS.east)--(p31.west); \draw[ar] (K.east)--(p31.west);
\draw[ar] (Q.east)--(p34.west);
\draw[ar] (T23.east)--(c24.west); \draw[ar] (T23)--(c32); \draw[ar] (T23.east)--(c33.west);
\draw[ar] (T.east)-|(c33.south);
\end{scope}
\begin{scope}[yshift=-6.357cm]
\node[ttl] at (-1.75,1.9) {\cite{D}: cliques, exponent $3/7$, height four};
\node[lib] (E) at (0,0.5) {embedding \cite{HS23}};
\node[lib] (N) at (0,-0.6) {contraction and subtraction \cite{NR25}};
\node[lib] (B3) at (0,-1.9) {form (B) \cite{HS24}};
\node[lib] (L3) at (0,-2.9) {form (L) \cite{HS24}};
\node[der] (adv) at (3,-2.4) {advice forms\\Prop.~A.1 of~\cite{B}};
\node[ele] (l21) at (3,1.1) {two runs\\Lem.~2.1};
\node[der] (l31) at (3,0) {contraction\\Lem.~3.1};
\node[der] (l41) at (5,0) {low degree\\Lem.~4.1};
\node[der] (l42) at (7,0) {small\\variance\\Lem.~4.2};
\node[res] (T3) at (9,0) {$n^{3/7}$\\Thm~1.1};
\draw[ar] (E.east)--(l31.west); \draw[ar] (N.east)--(l31.west);
\draw[ar] (l31)--(l41); \draw[ar] (l41)--(l42); \draw[ar] (l42)--(T3);
\draw[ar] (N.east)--(1.95,-1.25)--(2.2,-1.25)-|(l41.south);
\draw[ar] (l21.east)-|(T3.north);
\draw[ar] (B3.east)--(adv.west); \draw[ar] (L3.east)--(adv.west);
\draw[ar] (adv.east)-|([xshift=-8pt]T3.south);
\draw[ar] (L3.east)--(1.95,-3.4)--(2.2,-3.4)-|([xshift=8pt]T3.south);
\node[nt] at (10.05,0.75) {boxes Lem.~3.1--4.2 reused in this paper; two runs, (L) and advice forms not needed here};
\end{scope}
\begin{scope}[yshift=-11.076cm]
\node[ttl] at (-1.75,1.75) {\cite{A}: dense subgraphs, exponent $3/7$, height two};
\node[lib] (C) at (0,0) {cloning \cite{BBH18}};
\node[lib] (B2) at (0,-0.95) {form (B) \cite{HS24}};
\node[lib] (L2) at (0,-1.9) {form (L) \cite{HS24}};
\node[ele] (p22) at (3,1.0) {two samples\\Prop.~2.2};
\node[der] (lip) at (3,-1.9) {form (L),\\dense\\Lem.~4.1};
\node[res] (T2) at (5,0) {$n^{3/7}$\\Thm~4.2};
\draw[ar] (C)--(T2);
\draw[ar] (p22.east)-|(T2.north);
\draw[ar] (B2.east)-|([xshift=-8pt]T2.south);
\draw[ar] (L2)--(lip);
\draw[ar] (lip.east)-|([xshift=8pt]T2.south);
\node[nt] at (6.2,0.0) {Thm~4.2 subsumed by Cor.~\ref{cor:dense}, every exponent below $1/2$};
\end{scope}
\begin{scope}[yshift=-15.873cm]
\node[ttl] at (-1.75,3.05) {\cite{B}: cliques, exponent $2/5$, height six};
\node[lib] (I) at (0,2.2) {induced subgraphs};
\node[lib] (R) at (0,0.55) {resampling operators};
\node[lib] (B) at (0,-2.2) {form (B) \cite{HS24}};
\node[lib] (L) at (0,-3.2) {form (L) \cite{HS24}};
\node[der] (a2) at (3,2.2) {smoothing\\Lem.~5.2};
\node[der] (a3) at (3,1.1) {derived test\\Lem.~4.5};
\node[der] (a1) at (3,0) {resampling\\Lem.~2.2--2.3};
\node[der] (a4) at (3,-2.7) {advice forms\\Prop.~A.1};
\node[der] (b1) at (5,0) {anti-\\oscillation\\Thm~3.1};
\node[ele] (t4) at (5,-1.35) {one size\\Thm~4.4};
\node[der] (c1) at (7,0) {rescaled\\Cor.~\ref{cor:dense}};
\node[der] (d1) at (9,0) {tests of low\\sensitivity\\Cor.~4.6};
\node[der] (e1) at (11,0) {narrow\\windows\\Thm~6.1};
\node[res] (f1) at (13,0) {$n^{2/5}$\\Thm~7.1};
\draw[ar] (I)--(a2); \draw[ar] (R.east)--(a2.west); \draw[ar] (R.east)--(a3.west); \draw[ar] (R.east)--(a1.west);
\draw[ar] (a1)--(b1); \draw[ar] (b1)--(c1); \draw[ar] (c1)--(d1); \draw[ar] (d1)--(e1); \draw[ar] (e1)--(f1);
\draw[ar] (a3.east)-|(d1.north);
\draw[ar] (a2.east)-|(e1.north);
\draw[ar] (t4.east)-|([xshift=-10pt]d1.south);
\draw[ar] (B.east)--(1.95,-1.95)--(2.2,-1.95)-|([xshift=6pt]d1.south);
\draw[ar] (B.east)--(a4.west); \draw[ar] (L.east)--(a4.west);
\draw[ar] (a4.east)-|(e1.south);
\draw[ar] (L.east)--(1.95,-3.6)--(2.2,-3.6)-|(f1.south);
\node[nt,text width=2.6cm] at (11.15,2.45) {Thm~7.1 subsumed by Thm~\ref{thm:main}};
\end{scope}
\node[anchor=west,text=black!70] at (-1.75,-25.15) {discard set of \cite{H}, 31 families:};
\node[off,anchor=west] at (2.9,-25.15) {A: 3};
\node[off,anchor=west] at (4.1,-25.15) {B: 18};
\node[off,anchor=west] at (5.45,-25.15) {C: 10};
\node[anchor=west,text=hvtdark,font=\footnotesize,text width=7.1cm,align=left] at (6.75,-25.15) {three now enter proofs here, for quantum targets: Kolmogorov complexity (A), clique-complex topology (B), quantum information (B)};
\end{tikzpicture}
}
\caption{The hulls $\Hd_d(S)$ of Figure~2 of~\cite{H}, with a fourth panel, at the top, for the
results of this paper. The conventions are those of~\cite{H}: each numbered statement
is one rule application, placed in the column of the first round its published derivation
reaches, and labelled by its number in the paper named at the top left of the panel (in the
top panel, statements of~\cite{D} are marked as such). Shaded boxes depend on the library;
dotted boxes are proved from elementary steps alone; thick boxes are results. New in the top
panel: the filled orange library box is the element that came from outside the search
(the prefix argument of~\cite{PA}); the dashed orange library boxes are elements of the
discard set of~\cite{H} that enter a proof for the first time; orange outlines and arrows mark
steps checked to use the given test only by running it on classical graphs, which is why
the results hold for quantum algorithms. The orange notes in the lower panels say which old
results are subsumed and which boxes are reused. Edge-noise channels (for Cor.~3.2) and
elementary lemmas are omitted. The picture is a derivation diagram, not a region of a plane.}\label{fig:hull4}
\end{figure}

\paragraph{1. The reach moved by enlarging the library, at the same height.} The derivation of
the $3/7$ result in~\cite{D} has height four, and so does the derivation of
Theorem~\ref{thm:main}. The extra strength comes from a new library element, the prefix
maximal inequality, and not from a deeper round. If the target is outside the depth-four hull
of the old library, as the obstructions of~\cite{F} suggest but do not prove, this is the
situation of Corollary~3.7(a) of~\cite{H}: every support of the target at that depth contains a
new element, and further search within the old library at that depth could not have found one.
What is certain is weaker: the search recorded in~\cite{H} did not find a derivation, and the one
found here uses the new element.

\paragraph{2. The new element came from outside, and joined at an intermediate box.} The prefix
argument was found in a separate effort~\cite{PA}. On its own it reaches every exponent below
$1/2$, at height about two, with a weak rate. What this paper adds is that it fits the
small-variance box of~\cite{D} at round three, in place of the second-moment step (``two runs'')
that had stopped at $3/7$. Both halves are needed: without the peeling the same maximal lemma
gives advantage $k/\sqrt n$ (Remark ``Without peeling''), and without the maximal lemma the
peeled test was taken to $3/7$ in~\cite{D} and no further. Table~\ref{tab:reach} shows the
division of labour: the new element moves the reach, and the old depth-three chain moves the
order of the advantage.

\paragraph{3. The support is narrower than any of the old ones.} The new support uses one panel
of the old figure, and only part of it. What was particular to the $2/5$ result (random induced
subgraphs, resampling operators, smoothing, the anti-oscillation inequality, narrow windows) and
to the dense-subgraph result (cloning, the two-sample form) is outside it, and the old results
follow from the new ones: Theorem~7.1 of~\cite{B} and Theorem~1.1 of~\cite{D} from
Theorem~\ref{thm:main}, and Theorem~4.2 of~\cite{A} from Corollary~\ref{cor:dense}. By
Proposition~3.10(a) of~\cite{H}, those library elements are not essential for the new target.
They gave the earlier targets when those were found, and the embedding and the contraction
found in the same search are reused.

\paragraph{4. The form blamed for the loss drops out.} The obstruction paper~\cite{F} located the
loss beyond $3/7$ in the exponent of the one-vertex form (L) of the conjecture, which every old
clique derivation used at its last round. The new derivation does not use (L): the maximal lemma
handles the fixed size directly, and the only form of the conjecture needed is the binomial
bound, obtained from the search form. An obstruction stated for a support says nothing about
supports that avoid it; the way past was to remove the element, not to improve it.

\paragraph{5. The class of algorithms became a parameter, and rules acquired a label.}
In~\cite{H} every rule was a classical implication, and the hull was taken for one fixed class
of algorithms. Here each rule that transforms a test is also checked for how it uses the test it
is given: only by running it on classical graphs that it computes, reading only its output, and
analysing it through its acceptance probability. The steps marked in orange in
Figure~\ref{fig:hull4} have this property. A derivation whose test-transforming steps all have it
gives the same statement for every class of algorithms closed under such use, quantum
algorithms included; one step had to change for this, the coefficients of the peeling being
estimated by sampling instead of supplied as advice. In the terms of~\cite{H}, a rule carries an
access label as well as premises, and the hull is computed over the rules whose label fits the
class.

\paragraph{6. The discard set depends on the target.} Proposition~3.10(c) of~\cite{H} says that an
element of a discard set can be essential for another statement. The quantum targets of
Section~\ref{sec:more} show it three times: Kolmogorov complexity (graded A in~\cite{H}) gives
Item~5 of Proposition~\ref{prop:class}; the topology of the clique complex (graded B) gives
Corollary~\ref{cor:betti}; quantum information (graded B) gives Proposition~\ref{prop:query}. The
grades of~\cite{H} are grades for the classical fixed-size target and should be read with that
target attached.

\paragraph{7. The target is closed up to $n^{o(1)}$.} The old panels were ranked by exponent, with
room above each. Edge counting attains advantage of order $k^2/n$, so for the question of the
old figure no stronger box is left, except removing the factor $n^{o(1)}$ and finding the
constant, which for the binomial size is known~\cite{NR25}. The open questions move to other
targets, such as copies of a phase state~\cite{PII,PIII}.

\paragraph{8. What this says about the process.} The case study~\cite{H} stated as a hypothesis,
not a finding, that success depends more on whether the library contains a support at small
depth than on the amount of search. The result here is consistent with it: the decisive step was
one library element, found elsewhere, and once it was available the combination took little
search. It is one case and not a test of the hypothesis. It does show a pattern that the
definitions of~\cite{H} do not yet describe: two independent searches on one target, each with
its own hull, and a result obtained by moving one element from one library to the other.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}p{0.47\textwidth}cccp{0.15\textwidth}@{}}
\toprule
Library & Reach & Order & Height & Source \\
\midrule
(B), (L) & $1/3$ & $\sqrt{k^3/n}$ & -- & \cite{HS24} \\
(B), (L), random induced subgraphs, resampling operators & $2/5$ & -- & 6 & \cite{B} \\
(B), (L), cloning (dense subgraphs, restricted densities) & $3/7$ & -- & 2 & \cite{A} \\
(B), (L), embedding, contraction and subtraction & $3/7$ & $k^{7/6}n^{-1/2}$ & 4 & \cite{D} \\
search form, (B), prefix argument & $1/2$ & $n^{-\eps/8}$ & about 2 & \cite{PA} \\
search form, (B), embedding, prefix argument & $1/2$ & $k/\sqrt n$ & 2 & Sec.~\ref{sec:classical}, remark \\
search form, (B), embedding, contraction and subtraction, prefix argument & $1/2$ & $k^2/n$ & 4 & Thm~\ref{thm:main} \\
\bottomrule
\end{tabular}
\caption{Table~3 of~\cite{H} with three rows added. Reach is the largest exponent $\alpha$ with
vanishing advantage at $k=n^\alpha$; order is the bound on the advantage, up to $n^{o(1)}$,
where the source states one ($\eps=1/2-\alpha$); height is that of the derivation exhibited.
The height for~\cite{PA} is counted from its two-page proof and is approximate. All rows assume
the conjecture in the form listed; the last three hold for quantum tests under quantum search
hardness.}\label{tab:reach}
\end{table}
\appendix
\section{Ideas blocked by an AI safety filter}\label{app:blocked}

This paper was written with an AI system, and some of its text was generated under an
automated safety filter that can stop a response before it is complete. When that happened
during work on a mathematical step, the step is recorded here: what was being attempted, how
far it had gone, and what the manuscript says instead. The purpose is that a reader can tell
which gaps are mathematical and which are artefacts of the tooling. The filter gives no
reason, so none is offered.

No step of this paper has been stopped by the filter so far. The one entry recorded for the three companion papers concerns the proof of Theorem~II.2.11 and is listed in the appendix of~\cite{PII}, in preparation.

\end{document}